\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Universal Quadratic Lattices of Rank at Most Seven and Polynomial Universality Criteria in Fixed Degree},
 pdfauthor={Shiwei Chen},pdfsubject={Number theory},
 pdfkeywords={universal quadratic lattice, criterion set, discriminant, squarefree ideal}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\OF}{\mathcal O_F}
\newcommand{\ia}{\mathfrak a}
\newcommand{\ib}{\mathfrak b}
\newcommand{\ic}{\mathfrak c}
\newcommand{\id}{\mathfrak d}
\newcommand{\ip}{\mathfrak p}
\newcommand{\iq}{\mathfrak q}
\newcommand{\iv}{\mathfrak v}
\newcommand{\ih}{\mathfrak h}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Tcl}{T_{\rm cl}}
\newcommand{\Td}{T_{\rm diag}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\begin{document}
\title[Universal quadratic lattices in fixed degree]
 {Universal Quadratic Lattices of Rank at Most Seven and Polynomial Universality Criteria in Fixed Degree}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}. MIT License.}
\date{December 19, 2026}
\begin{abstract}
In each fixed degree at least two, only finitely many totally real fields
admit a universal integer-valued quadratic lattice of rank at most seven.
Testing values of norm $O(\sqrt D)$ already forces eight independent vectors,
where $D$ is the field discriminant. We prove this by closing a family
of tests under polarization and studying the faces of the resulting
convex polytopes. For sufficiently large $D$, testing through norm
$D^{21/5+\eps}$ decides universality. The exponent drops to $4+\eps$
in odd degree or in the absence of proper intermediate fields.
In every degree there are fields with $\gg\sqrt D/\log D$ indispensable
classes of norm at least $(1-o(1))D/e^e$, where $e$ is the degree.
\end{abstract}
\maketitle

\section{Three bounds for universality}\label{sec:intro}
Let $K$ be totally real of degree $e\ge2$, $O=\OK$,
$D=\abs{\operatorname{disc}K}$, and let $N$ denote absolute norm.
Write $O^+$ for the strictly totally positive integers of $K$.
A lattice $L$ is a finitely generated $O$-module spanning a quadratic
space over $K$ with $Q$ positive definite at every real place and
$Q(L)\subset O$. We allow projective modules throughout. We use the
full polarization $B(x,y)=Q(x+y)-Q(x)-Q(y)$. It is integral even when
$B/2$ is not. Universality means representing all of $O^+$.

\begin{mainthm}\label{thm:A}
For fixed $e\ge2$ and $t\in\Z_{>0}$ there are computable positive
constants $D_{e,t},c_{e,t}$ with the following property. If $D>D_{e,t}$
and $L$ represents every $tb$ with $b\in O^+$ and
$N(tb)\le c_{e,t}\sqrt D$, then $\rank L\ge8$. The bound is at least
nine if the stopping field in Section~\ref{sec:tree} has degree at
least two. In particular, up to isomorphism, only finitely many fields
of degree $e$ admit a universal lattice of rank at most seven.
\end{mainthm}

\begin{corollary}\label{cor:five}
Under the hypotheses of Theorem~\ref{thm:A} for $t=1$, five independent
representing vectors can be chosen with
$N\det(B(v_i,v_j))_{i,j\le5}\le c_eD$ for a computable $c_e$.
\end{corollary}

How far in norm must one test to decide universality, with no bound on
the rank of the lattice being tested? Let $T(K)$ be the least integer
cutoff such that representing every $a\in O^+$ with $Na\le T(K)$
suffices. Define $\Tcl$ and $\Td$ by restricting to classical lattices
($B/2$ integral) and free diagonal forms, respectively. A bounded norm
range contains only finitely many classes modulo squares of units,
by ideal counting and Dirichlet's unit theorem. One test per class
suffices. Existence of finite criteria follows from Chan and Oh
\cite[Theorem~5.7]{CO} and Kala, Kr\'asensk\'y and Romeo
\cite[Theorems~3.3 and 5.1]{KKR}.

\begin{mainthm}\label{thm:B}
For fixed $e\ge2$, $\eps>0$ and $D>D_{e,\eps}$,
\[
 \Td(K)\le\Tcl(K)\le T(K)\ll_{e,\eps}D^{21/5+\eps}.
\]
For odd $e$ or primitive $K$ the exponent may be replaced by $4+\eps$.
In particular $17/4$ works in every fixed degree without further
hypotheses. The constants and the discriminant cutoff are computable.
\end{mainthm}

Primitive means without proper intermediate fields. The first two
inequalities follow by inclusion. Every criterion contains the
minimal set $C_K$ of \cite{KKR} modulo unit squares. Thus for large
$D$, \cite[Question~6.2]{KKR} has the strict norm bound
$B_K=1+\lfloor D^{21/5+\eps}\rfloor$ for rational $\eps>0$, since
the proof tests through this power itself. One may take $\eps=1/20$.
The individual bound of Theorem~\ref{thm:individual} holds for all $D$.

For lower bounds let $J=O^\vee$ be the trace dual of $O$, and let
$\Pi$ be orthogonal projection off the constants in the real embedding
space $\R^e$. Our separation hypothesis is
\begin{equation}\label{eq:sep}
 \norm{\Pi x}_2\ge cD^\eta\qquad(x\in O\setminus\Z)
\end{equation}
with $c,\eta>0$ fixed. A class is \emph{mandatory} in a category if
every finite universality criterion for that category contains it.

\begin{mainthm}\label{thm:C}
Assume \eqref{eq:sep} and let $\delta\in J$ be totally positive and
primitive in the free abelian group $J$, with $t=D\,N\delta\le t_0$.
For sufficiently large $D$ there are $\gg\sqrt D/\log D$ distinct
classes modulo unit squares of additively indecomposable $a\in O^+$
with squarefree principal ideal and
\begin{equation}\label{eq:lower}
 Na\ge \frac{D}{t e^e}\left(1-O\big((\log D)^{-2/(e-1)}\big)\right).
\end{equation}
They are mandatory for all three categories and also for strictly
nonclassical lattices. In particular \eqref{eq:lower} is a lower
bound for $\Td(K)$, $\Tcl(K)$ and $T(K)$. Constants depend only
on $e,c,\eta,t_0$.
The conclusion holds with $t=1$ for the degree-$e$ subfields of
$\Q(\zeta_q)$ for primes $q\equiv1\pmod{2e}$.
\end{mainthm}

Here $t=[J:\delta O]$ is independent of the multiplier in Theorem~\ref{thm:A}.

\subsection{Context and proof outline}
For real quadratic fields the rank-seven finiteness assertion is due
to Kim, Kim and Park \cite{KKP} (2022). Kala, Kr\'asensk\'y, Park,
Yatsyna and \.Zmija \cite[Theorem~1.2]{KKPYZ} (2025) give explicit
bounds for fixed multiples, applicable to integer-valued forms by
passing to $2Q$. Kim's octonary diagonal lattices over infinitely
many $\Q(\sqrt{n^2-1})$ with $n^2-1$ squarefree \cite{Kim} show that
seven is sharp uniformly in the degree. For the classification of
Kim's particular form see \cite{Kominers}.

Kala and Yatsyna \cite{KY} proved fixed-degree finiteness in rank three.
Kala, Kominers, Oller and Yatsyna \cite[Theorems~1.2--1.3]{KKOY}
settled the classical ternary classification, with fields
$\Q(\sqrt2),\Q(\sqrt3),\Q(\sqrt5)$, and bounded the degree for
arbitrary universal ternary lattices by $<2000$.
The existence of families of large minimum rank in every degree
\cite{Yat} and bounds for the maximum of this rank over fields of
bounded discriminant \cite{ChenR} address a different quantifier.
Here the rank obstruction must hold in \emph{each} sufficiently
large field.

The use of a bounded Gram matrix over a subfield has precedents in
\cite{Kala,Dol,KY}. For the two quaternary blocks over a quadratic
field see \cite[\S5]{Survey}. Our second block is built recursively.
Its own pairings prescribe further tests. This makes the limiting
pairings affine on a polytope in each fiber of embeddings, and
opposite faces give independent directions. For quadratic extensions
of a fixed base we can retain whole lattices of signed values
(Theorem~\ref{thm:relative}). Appendix~\ref{sec:appendix} gives
nine explicit values forcing rank nine over quadratic extensions of
$\Q(\sqrt5)$ when $D_K\ge10^{82}$.

Kala, Man, Visser and Yatsyna \cite[Theorems~1.1, 1.3 and 10.2]{KMVY}
proved an explicit Tartakowsky theorem and obtained exponential
criteria for real quadratic fields, from discriminant $1641$ in the
classical case and $25761$ in the integer-valued case. We use their
idea of adjoining a vector chosen for the target. A Fourier estimate
on the trace torus keeps the dependence on the discriminant
polynomial. Section~\ref{sec:direct} proves the exponent $5+\eps$
directly. Section~\ref{sec:moment} improves it by averaging over
numerators. Finally, we sieve the trace-one simplex used in
\cite{Yat}, allowing the window to shrink about its barycenter.
The sieve supplies the squarefree values needed for the criticality
criterion of \cite[Theorem~4.2]{KKR}.

\section{Small quadratic spaces and a bounded list}\label{sec:old}

We use two obstructions at the level of spaces. The distinction
between one real embedding and all real embeddings will matter.

\begin{lemma}\label{lem:space}
Let $E\subset\R$ be a number field. A quadratic space definite positive
at this embedding that represents every positive rational integer
has dimension at least three. Over a totally real field $F$ of odd
degree, a totally positive definite space representing $\OF^+$ has
dimension at least four.
\end{lemma}
\begin{proof}
One can increase the dimension by adjoining positive squares. A binary
space representing 1 is $\langle1,b\rangle$ with $b>0$ in the given
embedding. By Chebotarev there is a prime of $E$ inert in
$E(\sqrt{-b})$, of absolute residue degree one, away from $2$, the
support of $b$ and rational ramification. Indeed the extension is
quadratic and prime ideals of higher degree up to norm $x$ number
$O_E(\sqrt x)$. At this prime every nonzero $x^2+by^2$ has even
valuation, by removing the common power of a uniformizer and reducing.
The underlying rational prime has valuation one.

For a ternary $\langle a,b,c\rangle$ the quaternion algebra
$(-ab,-ac)$ ramifies at all real places. By reciprocity it ramifies
at a finite place if $[F:\Q]$ is odd. There its norm
$\langle1,ab,ac,a^2bc\rangle$ is anisotropic. The first three terms
are isometric to the original form times $a$, so the original form
misses the local square class of $-abc$. Use weak approximation to
choose a totally positive element of that class and multiply by a
rational square to clear denominators.
\end{proof}

\begin{lemma}\label{lem:old}
For a fixed totally real $F$ of degree $f$ and fixed $t\in\Z_{>0}$
there is a computable finite list in $t\OF^+$ with the following
property. In any representation of the list whose full pairings lie
in $\OF$ and whose Grams are positive semidefinite at every place
of $F$, one can select either four independent vectors or three
independent vectors spanning an $F$-space isotropic at every finite
place. For odd $f$ one can always select four.
\end{lemma}
\begin{proof}
Enumerate $t\OF^+$ by increasing house (maximum absolute conjugate).
For each prefix enumerate symmetric integral full Grams of the
representatives, testing the diagonal, positivity at every embedding
and rank below three, or below four for odd $f$. The search for
each prefix is finite by Cauchy--Schwarz and discreteness of $\OF$
in its embedding space. If every prefix passed, finite branching
would give an infinite compatible Gram. A nonsingular principal
block of maximum rank spans modulo the radical. Indeed solving for
the pairings against that block realizes all columns in its space,
since the Schur complement on each finite extension is zero.
After division of the quadratic form by $t$, Lemma~\ref{lem:space}
gives a contradiction. Thus some prefix forces the indicated rank.

For each possible ternary block of this prefix, test finite isotropy.
Only the primes dividing twice its determinant need attention, by
nonsingularity over odd finite fields and lifting. Local Hilbert
symbols decide the remaining tests. If anisotropic at a finite place,
the ternary misses a local square class as in Lemma~\ref{lem:space}.
Indeed an isotropic quaternion norm is hyperbolic and its ternary
subspace would be isotropic. Append a target in $t\OF^+$ in the
missed class, using approximation after division by $t$. If its
representative were in the span, its coordinates would lie in $F$
by inversion of the Gram. This also proves the assertion for
representations over an extension with the stated pairing property.
\end{proof}

\begin{lemma}[Specialization]\label{lem:spec}
Let $G_i$, $1\le i\le e$, be positive semidefinite real Gram matrices
on the positive integers with $(G_i)_{kk}=k a_i$, $a_i\ge0$.
Suppose the tuples $((G_i)_{kl})_{i=1}^e$ generate a discrete additive
group. At each $i$ with $a_i>0$ the rank is at least three. It is at
least four if the entries at $i$ span a rational vector space of
dimension one.
\end{lemma}
\begin{proof}
A discrete subgroup is a lattice in its real span. To see finite
generation, reduce modulo a maximal real-independent subset of the
group, leaving finitely many points in a compact parallelepiped.
Thus the entries at $i$ divided by $a_i$ are rational linear
combinations of finitely many real parameters. Suppose their matrix
has rank $h\le2$. Record the diagonal equations and the vanishing of
all minors of order $h+1$ as polynomials in the parameters. A finite
subcollection spans these polynomials over $\Q$, since their degrees
are bounded. Require also positive definiteness of one fixed nonsingular
principal block of size $h$. The real closed field transfer principle
now gives a solution in the real algebraic numbers. All the parameters
lie in a \emph{single} number field $E\subset\R$. For each $k$, inversion
of the specified block realizes the pairings of column $k$ over $E$.
The bordered determinant gives squared length $k$. This contradicts
Lemma~\ref{lem:space}. In the rational line case all normalized entries
are rational already, so the same construction also rules out $h=3$
over $\Q$.
\end{proof}

\section{The first integers outside a subfield}\label{sec:limit}

Fix $F\subsetneq K$, with $F$ and $e$ fixed, and put
\[
 H=\min_{z\in O\setminus F}\abs{z}_\infty,\qquad
 \abs{\theta}_\infty=H,\quad\theta\in O\setminus F.
\]
Write $I_j$ for the embeddings of $K$ above the $j$th embedding
$\sigma_j$ of $F$, and $z_i$ for the image of $z$ at $i\in I_j$.
Let $P$ subtract the mean separately in each fiber $I_j$, and write
\[
 p(z)=P((z_i/H)_i),\qquad
 d_i(u)=u_i-\min_{l\in I_j}u_l\quad(i\in I_j).
\]
The kernel of $p$ on $O$ is $\OF$, by the relative trace. For any
$z\in O$ choose a positive lift $\beta(z)\in z+\OF$ with
\begin{equation}\label{eq:lift}
 \beta(z)_i=H d_i(p(z))+b_j,\qquad 0<b_j\le A_F.
\end{equation}
Indeed round the negative fiber minima shifted up by a constant
larger than a fundamental cell radius of $\OF$. Take $A_F$ to be
an integer larger than twice this shift. In particular
\begin{equation}\label{eq:gap}
 p(z)=0\qquad\text{or}\qquad \max_i d_i(p(z))\ge 1-A_F/H.
\end{equation}
By Minkowski's second theorem for the cube, the successive minima
of $O$ satisfy
\begin{equation}\label{eq:height}
 H^{e-f}\le\prod_{i=1}^e\lambda_i\le\sqrt D.
\end{equation}
All minima are at least one by norms, and at most $f$ are below $H$.

\begin{proposition}\label{prop:new}
For $H$ sufficiently large, take representatives of a fixed bounded
list of old targets from $t\OF^+$ and select any independent block
among them. Further tests from $tO^+$ of norm $O(\sqrt D)$ force at
least
\[
 h_f=\begin{cases}4&f=1,\\3\cdot2^{f-1}&f\ge2\end{cases}
\]
independent representatives modulo the selected span. The number
of tests, the norm constant and the threshold for $H$ admit computable
bounds in terms of $F,e,t$ and the list. The tests may be chosen
successively using previous representatives.
\end{proposition}

\subsection{Producing the directions}
Start with the label $\theta$. A label $z$ prescribes the test
$t\beta(z)$ and a representative $v_z$. Retain every previous label.
In round $n$ add all sums of at most $n$ terms drawn, with repetition,
from $\theta$ and the full pairings $B(v_z,v_{z'})$ already available,
each multiplied by an element of $\OF$ whose coordinates in a fixed
integral basis have absolute value at most $n$. Include also the zero
sum. These are formal expressions, so equal values need not be
identified. Each fixed round is finite. Inductively all houses of
its labels divided by $H$ are bounded by computable constants, using
\eqref{eq:lift} and
$\abs{B(v,w)_i}\le 2\sqrt{Q(v)_i Q(w)_i}$. One coordinate per fiber
of each test is at most $tA_F$. Hence its norm is $O(H^{e-f})$,
as desired by \eqref{eq:height}.

For any fixed round and large $H$ the old pairings are in $\OF$,
as are the pairings of old with new, since their houses are
$O(1)$ and $O(\sqrt H)$ respectively. The projection of each new
vector onto the selected old span has coefficients in $F$ in that
basis. Its quadratic value is thus constant in each fiber and bounded
by $tA_F$ at a minimizing lift. This bounds the projection at
\emph{every} embedding. In particular after dividing the Gram of
$B/2$ by $tH$ the projected part tends to zero.

\subsection{A system of limiting Grams}
Suppose there are failures for arbitrarily many rounds with $H$
arbitrarily large. Order the embeddings within each fiber and pass
to a diagonal subsequence so that $p(\theta)$ and all entries of the
new Grams $G=B/(2tH)$ converge on fixed finite sets. The limiting
matrices are positive semidefinite of rank $\le h_f-1$ at each
embedding, by the vanishing of the projected part and the minors of
the residual Gram. Realize the symbol $x$ at embedding $i$ by a
vector $x_i$ in a Euclidean space $V_i$ of dimension $h_f-1$.

The limits of the $p(z)$ form an $\OF$-module $\Lambda$ with the
componentwise embedding action. Indeed $P$ commutes with this action
and every finite combination is eventually a label. It is discrete
by \eqref{eq:gap}, and nonzero by that inequality for $\theta$.
For every $u\in\Lambda$ there is a symbol $x$ with
$\norm{x_i}^2=d_i(u)$. For each pair of symbols,
\begin{equation}\label{eq:pair}
 P\big((\langle x_i,y_i\rangle)_i\big)\in(2t)^{-1}\Lambda ,
\end{equation}
since the corresponding full pairing occurs as a label. Both properties
are needed. The prescribed lengths alone give no arithmetic control on mixed
pairings.

Write $W=\Q\Lambda$, an $F$-space of dimension $d\ge1$. Discreteness
identifies $W\otimes_\Q\R$ with its real span in $\R^e$. Under this
identification
\[
 W\otimes_\Q\R=\bigoplus_{j=1}^f W_j,\qquad
 W_j=W\otimes_{F,\sigma_j}\R\ \subset\ P(\R^{I_j}).
\]
Indeed the idempotents in $F\otimes_\Q\R$ project onto the fibers.
Each $W_j$ has dimension $d$, and a nonzero element of $W$ has
nonzero image in each $W_j$. For any $u\in\Lambda$ consider one
symbol for each $ku$, $k\ge1$. Their Gram entries vanish at a common
minimum of $u$ in each fiber. On tuples with these prescribed zeros,
centering has a linear inverse on its image, obtained by subtracting
the centered value at the chosen minimum. Thus \eqref{eq:pair}
gives discreteness for the uncentered Gram tuples of this ray.
Lemma~\ref{lem:spec} gives at least three dimensions wherever
$d_i(u)>0$. In particular even just the initial ray and its multiples
exclude residual rank two, which suffices for the five vectors of
Corollary~\ref{cor:five}.

\subsection{Facets and chambers}\label{sec:faces}
In $W_j^*$ let $\mathcal P_j$ be the convex hull of the coordinate
functionals $\ell_i$, $i\in I_j$. Their differences separate $W_j$
because its elements are centered. Thus the polytope has affine
dimension $d$. Choose one index for each vertex. By \eqref{eq:pair},
the uncentered pairings of two symbols in this fiber have the form
\begin{equation}\label{eq:affine}
 \langle x_i,y_i\rangle=b_j+\ell_i(w_j),\qquad i\in I_j,
\end{equation}
where $w_j$ is the image of a single $w\in W$ common to all fibers.
For real combinations of symbol tuples in a fixed fiber this identity
still holds with linear part in $W_j$. Agreement on vertices determines
the values at every coordinate, including repeated and nonvertex
functionals.

A chamber specifies a unique minimizing vertex in each fiber, by
strict inequalities against the other vertices. Every choice is
possible. Each vertex has a full-dimensional open cone of exposing
directions and $\bigcup_{n\ge1}n^{-1}\Lambda$ is dense in
$\bigoplus W_j$. The symbols of a chamber are those with directions
there. At every nonminimizing vertex they span at least three dimensions,
by applying the ray argument to one lattice point of the chamber.

Fix a facet $S$ of $\mathcal P_j$ and choose $\theta_S\in W_j$
exposing $S$ as the minimum. Consider a chamber whose $j$th minimum lies on $S$. In the space
$\bigoplus_{i\in I_j}V_i$ the real span of its symbols contains
a tuple $X_S$ satisfying $\norm{(X_S)_i}^2=d_i(\theta_S)$ for
all $i\in I_j$.
Indeed perturb $\theta_S$ towards an exposing direction for the
chosen vertex, and take interior directions in the other fibers.
Approximate these successive interior points within the chamber by
$u/n$ with $u\in\Lambda$, with errors tending to zero. Divide the
corresponding symbol vectors by $\sqrt n$. The tuples in the fixed
fiber are bounded, so a subsequence converges in the indicated
finite-dimensional span. This constructs $X_S$ separately for
each chamber.

In \eqref{eq:affine} the pairing of $X_S$ with any symbol tuple
vanishes on $S$. Its linear part therefore lies on $\R\theta_S$.
If the pairing also vanishes at any vertex off $S$, it vanishes
everywhere in this fiber. In particular tuples for distinct facets
are orthogonal at each coordinate, since two distinct facets together
affinely span the polytope.

\subsection{One base embedding}
Suppose $f=1$, so $\dim V_i=3$. If a facet misses two vertices $v,w$,
pair its tuple with symbols minimizing at $v$. All these pairings
vanish on the facet and at $v$, hence at $w$. This is impossible
since the tuple is nonzero there and the symbols span three dimensions.
Consequently the polytope is a simplex. Indeed if each facet misses
only one vertex, each vertex has an opposite facet (some facet must
omit it, by boundedness). Applying the corresponding affine equations
to an affine dependence kills every coefficient.

For distinct vertices $v,w$, put
\[
 U=\{u\in W:(\ell_v-\ell_w)(u)=0\}.
\]
For any other vertex $i$, take a tuple for the facet opposite $i$
from the chamber minimizing at $v$. Pair it with the symbols minimizing
at $w$. Before the real combination forming the tuple, the linear
parts of these pairings lie in $U$, by vanishing at both $v$ and $w$.
After combination they lie in $U\otimes_\Q\R$. Some such pairing
is nonzero at $i$ by full spanning there. Thus this last space
contains the $d-1$ normals opposite the vertices other than $v,w$.
They are independent, since affine functions on a simplex modulo
constants are vertex values modulo constants. Hence
$\dim_\Q(\ell_v-\ell_w)(W)=1$, using also separation of the vertices.
For $d=1$ the dimension follows directly.

Now take the multiples of a direction minimizing at $v$. Their
pairings at $w$ equal their differences between $w$ and $v$, and so
belong to this rational line. Lemma~\ref{lem:spec} requires four
dimensions at $w$, a contradiction.

\subsection{Several base embeddings}\label{sec:descent}
Suppose $f\ge2$. First assume some $\theta_S$ is proportional to
the image of a nonzero element of $W$. Choose $u\in\Lambda$ on
this ray at $j$, clearing denominators and adjusting the sign.
Multiply $u$ by elements of $\OF$ positive at $j$ with the $2^{f-1}$
different signs at the other places, using weak approximation.
Take the positive integral multiples of each of these directions.

Between different lists the linear part in \eqref{eq:affine} lies
at $j$ on the normal line because both symbols vanish on $S$.
Consequently $w\in Fu$, as seen by extending $u$ to an $F$-basis
of $W$ and comparing coordinates at $j$. In a fiber where the signs
differ, the uncentered pairing vanishes both at a maximum and at a
minimum of the image of $u$. That image is nonconstant, so the
coefficient of $u$ in $w$ must vanish. At $j$ the pairing is now
constant and zero on $S$. At any vertex off $S$ we obtain $2^{f-1}$
orthogonal subspaces of dimension at least three, a contradiction.

Suppose instead that no facet normal in any fiber lies on such a
line. Fix $j,S$ and take the smallest $F$-subspace $U$ of $W$
whose extension $U_j$ contains $\theta_S$. This exists since scalar
extension preserves intersections of two subspaces and dimension
is finite. We have $\dim_F U\ge2$. In each other fiber $k$, choose
three vertices whose restrictions to $U_k$ are distinct. This is
possible since the restrictions affinely span $U_k^*$. Fix one
minimizing vertex on $S$ at $j$ and use all $N_0=3^{f-1}$ choices
among these three vertices in the other fibers.

The tuple $X_S$ obtained from one of these chambers pairs to zero
throughout fiber $j$ with every symbol of any other chosen chamber.
Indeed, at a place $k$ where their choices differ, say $v,w$, the
linear parts of the mixed pairings before combination belong to
\[
 U_{vw}=\{z\in W:(\ell_v-\ell_w)(z_k)=0\}.
\]
This is an $F$-subspace, since multiplication by a scalar acts at $k$
through $\sigma_k$. It does not contain $U$ by the choice of vertices.
By minimality of $U$, its extension at $j$ cannot contain $\theta_S$.
The linear part after real combination lies both in this extension
and on $\R\theta_S$, so is zero. Vanishing on $S$ removes the
constant. By linearity this orthogonality holds also between the
constructed tuples.

At a vertex outside $S$, one chamber contributes at least three
dimensions and the others give $N_0-1$ mutually orthogonal additional
vectors. For $f\ge4$, $N_0+2\ge3\cdot2^{f-1}$. For $f=2,3$, the
assumed upper bound is exactly $N_0+2$. A vertex off two facets would
then give $2N_0>N_0+2$ mutually orthogonal vectors by the two facet
constructions. Thus each vertex is off exactly one facet. To see
that this again gives a simplex, for each facet pick a vertex off it.
The corresponding nonnegative affine defining functions are linearly
independent by evaluation at those vertices. There are at most $d+1$
facets, and a bounded full-dimensional polytope needs at least $d+1$.
Equivalently the facet normals must positively span $W_j$, and with
$d+1$ facets any $d$ of the normals are independent. The intersection
of the other $d$ facets determines the unique vertex off each facet.

For any two distinct vertices $i,l$ the symbols minimizing at $i$ in
fiber $j$, with other fibers unrestricted, now span \emph{all} of
$V_l$. Indeed repeat the $N_0$-chamber argument with the facet opposite
$l$ and with $i$ fixed. Its lower bound there is $N_0+2$.

Choose a tuple supported at $i$ among the vertices, from a chamber
minimizing at $v\ne i$. Write it at $j$ as a real combination of
symbols $x_1,\ldots,x_b$ of this chamber. For any symbol $y$
minimizing at $i$ in fiber $j$ the pairing with the tuple vanishes
at all vertices, hence its linear part is zero. Write $w_{py}\in W$
for the linear part of the pairing of $x_p,y$ before combination.
Consider the system over $F$
\begin{equation}\label{eq:kernel}
 \sum_{p=1}^b z_p w_{py}=0\quad\text{in } W
       \qquad(y\text{ minimizing at }i).
\end{equation}
In an $F$-basis of $W$ these rows span a finite-dimensional row space
in $F^b$. Its kernel after extension at $j$ is spanned over $\R$ by
the images of the $F$-kernel, by row reduction. It contains the real
coefficients of our tuple. Since evaluation at $i$ is a real linear
map nonzero on this kernel, some $F$-solution also has nonzero
evaluation at $i$.

Use that solution to combine the $x_p$ with coefficients
$\sigma_j(z_p)$ in fiber $j$. Its uncentered pairing with each $y$
in \eqref{eq:kernel} is constant there and vanishes at $v$. By the
full spanning just proved the combination vanishes at every vertex
$l\ne i$. Its centered self-pairing is the $j$-image of
$\sum_{p,q}z_pz_q w_{p x_q}\in W$, by bilinearity. It is nonzero
and normal to the facet opposite $i$. This contradicts the exclusion
of $F$-rational normal lines and finishes the limiting argument.

\subsection{A terminating search}\label{sec:effective}
To make Proposition~\ref{prop:new} effective one must find a failed
finite system without estimating a convergence rate. At step $n$
use the first $n$ rounds with the same formal labels every time.
Start with the centering of a tuple in $[-1,1]^e$, requiring its
maximum fiber range to be at least $1-A_F/n$. Form further directions
by the prescribed linear combinations, using $2tPG$ for full pairing
directions, where the unknown matrices $G_i$ are the scaled Grams.
For each direction $u$ require
\[
 u=0\quad\text{or}\quad \max_i d_i(u)\ge1-A_F/n.
\]
The diagonal for its symbol at $i\in I_j$ is $d_i(u)$ plus a common
correction in $[0,A_F/n]$ for that symbol and fiber. Require $G_i$
positive semidefinite and allow a positive semidefinite matrix $E_i$
with diagonal at most $A_F/n$ such that $G_i-E_i$ is positive
semidefinite of rank at most $h_f-1$.

These finite systems are decidable by real quantifier elimination,
including the minima by finite disjunctions. Coefficients are real
algebraic. For fixed earlier rounds the diagonal bounds and
Cauchy--Schwarz bound all variables uniformly in later $n$. Feasibility
for unbounded $n$ would therefore give exactly the impossible limit
above, including the module property and \eqref{eq:pair}. Search to
the first infeasible $n$. Compute an upper bound $C$ for the normalized
diagonals in these rounds by the earlier recursion using $H\ge1$.
If $U$ bounds the old houses, take $H\ge n$ and $H>2U+4UtC$.
Then old and mixed pairings have house less than $H$. A rank failure
would realize the system, using the actual old projections for $E_i$.
This proves Proposition~\ref{prop:new}.

\subsection{Uniformity in the field}\label{sec:tree}
\begin{proof}[Proof of Theorem~\ref{thm:A} and Corollary~\ref{cor:five}]
Begin with $F=\Q$. At each field of degree $f<e$ use the finite
list from Lemma~\ref{lem:old} and choose an integer threshold $M$
from Proposition~\ref{prop:new}, also larger than twice the maximum
old house. Stop there if $H\ge M$. Otherwise pass to $F(\theta)$.
There are only finitely many possible next fields. For each
$2\le a\le e$ enumerate monic integer polynomials of degree $a$
with coefficient of $X^{a-i}$ bounded in absolute value by
$\binom ai M^i$. Include all factors over $F$ giving totally real
extensions of strictly larger absolute degree dividing $e$, with
all possible embeddings. The degree increases, so this is a finite
computable tree. Take $D_{e,t}$ at least the maximum discriminant
of its degree-$e$ leaves, or 1 if there are none.

Above this bound there is a proper stopping field. Old pairings
belong to $\OF$ and their Gram is positive semidefinite at all its
places since each extends to $K$. The two lemmas and the proposition
give $4+4$ dimensions for $f=1$ and at least $3+3\cdot2^{f-1}$
otherwise. Maximize the norm constants over the tree, including the
bounded old norms. The finiteness assertion follows by Hermite's
theorem. Finally choose three old vectors and two representatives
independent modulo the selected old span. Hadamard at each embedding
bounds the norm of their full determinant by $2^{5e}$ times the
product of their five value norms. Only two cost $O(\sqrt D)$.
\end{proof}

\section{Quadratic extensions of a fixed field}\label{sec:relative}

Write $R(F)$ for the least universal rank. For a fractional ideal
$A$ of $F$ and $\tau\in\{+,-\}^f$, let $R_F(A,\tau)$ be the least
rank of a quadratic $\OF$-lattice with values in $A$, definite with
sign $\tau_j$ at each place $j$, representing all elements of $A$
of signature $\tau$. We allow projective modules and require the
quadratic values themselves to lie in $A$. Negation interchanges
opposite signs. Multiplication of $A$ by a principal factor permutes
the sign labels upon scaling the form.

\begin{theorem}\label{thm:relative}
Fix a totally real field $F$ of degree $f$. For all but finitely many
totally real quadratic extensions $K/F$, if $A$ represents the module
class of $\OK/\OF$, then
\begin{equation}\label{eq:relative}
 R(K)\ge R(F)+\tfrac12\sum_\tau R_F(A,\tau)
 \ge R(F)+2^{f-1}
 \begin{cases}4& f\text{ odd},\\3& f\text{ even}.\end{cases}
\end{equation}
The same holds in the classical category, requiring $B/2$ to have
values in the coefficient ideal. If $A$ is principal and units
realize all signatures, the middle expression is $(1+2^{f-1})R(F)$.
\end{theorem}
\begin{proof}
Multiply $A$ and its form by a scalar of signature $\tau$ to reduce
to positive values in an ideal $I$. Since $c^2\OF\subset I$ for a
positive integer $c$, a space representing $I^+$ represents $\OF^+$
after division of vectors by $c$. Lemma~\ref{lem:space} gives the
second inequality.

These least ranks are finite. For $x\in I^+$ of sufficiently large
norm, Minkowski's theorem applied to $c\OF$ with half sides
$\sqrt{\sigma_j x}/2$ gives a nonzero $z$ with $x-z^2\in I^+$.
Thus indecomposables have bounded norm. After clearing denominators,
ideal counting and the unit theorem give finitely many orbits of
them modulo unit squares. Every positive element decomposes by
decreasing trace, which has a positive discrete step on $I$.
Use one diagonal coefficient per orbit repeated the Pythagoras
number of $\OF$ times, finite by \cite[Corollary~3.3]{Lift}.
This represents each sum by grouping its summands within each orbit.

The quotient $\OK/\OF$ is torsion-free of rank one, hence projective.
Fix one ideal $A$ in each class. A splitting extends $F$-linearly
and gives
\[
 \OK=\OF\oplus A\theta,\qquad \pi(b+a\theta)=a .
\]
Order the lifts at each place $j$ by decreasing value of $\theta$
and write $g_j$ for the positive difference. Subtracting the two
rows in each pair in the embedding determinant gives
\begin{equation}\label{eq:gaps}
 \sqrt{D_K}=D_F\,NA\prod_j g_j .
\end{equation}
Multiplication of $\theta$ by a unit preserves the decomposition.
By the unit theorem for the fixed $F$, balance $\log g_j$ modulo
the unit lattice after subtracting their mean. Reordering the lifts
gives $g_j\asymp_F D_K^{1/(2f)}=:H_0$.

An infinite sequence of counterexamples has, on a subsequence,
$D_K\to\infty$, a common $A$, and common bounded universal rank by
the finiteness above. For every $b\in\OF^+$ choose an old
representative. For each $0\ne a\in A$ take a representative of
$\beta(a\theta)$ from \eqref{eq:lift}. At $j$ this target has one
bounded component and one of size $\abs{\sigma_j a}g_j+O_F(1)$.
The first lift is large exactly when $\sigma_j a>0$.

For each fixed pair of symbols the $\pi$-image of its full pairing
belongs to $A$ and is bounded at all embeddings. Indeed take the
difference of the two lifted pairings and divide by $g_j$. If one
symbol is old, the quotients tend to zero. For distinct new signatures,
at a place where they differ both lifted pairings are $O(\sqrt{H_0})$,
so the quotient there tends to zero. In each of these cases the
image is eventually zero, since every nonzero element of $A$ has
absolute norm at least $NA$. Such pairings are therefore in $F$.
At an old-to-new pair they are bounded, by measuring at the small
lift. At a pair of distinct new signatures they are $O(\sqrt{H_0})$
at every embedding, by using a lift where at least one value is small.

Pass to a diagonal subsequence on which old Grams and the $\pi$-images
of all new pairings stabilize entry by entry, by discreteness. In each
signature use the stabilized images divided by two as a Gram over $F$.
Its diagonal is $a$ on the symbol indexed by $a$. At $j$ multiplying
by $\tau_j$ gives the limit of the Gram of $B/2$ at the large lift
divided by $g_j$, since the small-lift Gram divided by $g_j$ vanishes.
It is positive semidefinite, of rank bounded by the ambient rank.
The old Gram of $B/2$ has the same properties with positive sign.

Quotient by the radical in each block. A nonsingular principal block
spans, and inversion puts all symbol coordinates in a fixed finitely
generated fractional module, since the pairings lie in $A/2$ or
$\OF/2$. The $\OF$-span is finitely generated by Noetherianity.
The diagonal values and full pairings give quadratic values in $A$
or $\OF$, as required. In the classical case the half-pairings
themselves have the required integrality. Thus these lattices realize
the respective representation problems.

At the first lift of one fixed place $j$ retain the old block and all
signatures with $\tau_j=+$. Scale each new vector by $g_j^{-1/2}$.
The mixed blocks tend to zero by the bounds above. Take finite
principal blocks realizing each limiting rank. Their rank sum cannot
exceed the common ambient rank, by continuity of minors. Exactly one
signature from each opposite pair occurs, proving \eqref{eq:relative}.
The assertion about principal ideals follows by choosing generators
of all signs.
\end{proof}

\section{A polynomial Tartakowsky bound}\label{sec:individual}

Let $\iv(L)$ be the integral ideal with valuations given by local
determinants of $B$ in local module bases. Write $V=N\iv(L)$,
$m=\rank L$, $l=em$ and $X=Na$ for $a\in O^+$. Set
\[
 U_l=2\cdot5^l(l+1)!,\quad C_{e,m}=2^{10em+10e}(1+U_l),\quad
 c_{e,m}^{(0)}=(2^{-12}/m!)^e\,2^{-16e-5e(m-1)}.
\]

\begin{theorem}\label{thm:individual}
Let $m\ge5$ and assume $a$ is represented by $L$ over the completed
local ring at every finite place. Then $a$ is represented by $L$ if
\begin{equation}\label{eq:individual}
 X>\max\left\{4^eD^2,\
 \left(2 C_{e,m}\big(c_{e,m}^{(0)}\big)^{-1}D^{m+1}V^{m+1+5(m-1)}\right)^8\right\}.
\end{equation}
There is no lower restriction on $D$.
\end{theorem}

\subsection{The torus and a disjoint choice of parameters}
We give the Fourier calculation also for a nonzero integral ideal
$\ia$ containing $a$ and all values of $L$. This will allow a local
normalization in Section~\ref{sec:modules}. Write $A=N\ia$, $Z=X/A$,
$J_{\ia}=\ia^{-1}J$, $a_i=\sigma_i(a)$ with the embeddings now
indexed directly by $i$, and $\ee(s)=\exp(2\pi\ii s)$. In coordinates
orthonormal for the real $B_i$, the covolume is
$\covol(L)=D^{m/2}\sqrt V$. For a free module this follows by the
embedding determinant. Passage from a free sublattice of finite
index to $L$ divides the covolume by the index and $V$ by its square,
as follows in local bases.

On $\R^e/J_{\ia}$ with probability measure $A\sqrt D\,dx$ put
\[
 \Theta_L(x)=\sum_{v\in L}
 \exp\left(-2\pi\sum_i Q_i(v_i)/a_i\right)
 \ee\left(\sum_i x_i Q_i(v_i)\right).
\]
The coefficient at $a$ is $\exp(-2\pi e)$ times the number of
representations, by absolute convergence and orthogonality.
Centers $\xi\in K/J_{\ia}$ have conductor
$\iq=\{b\in O:b\xi\in J_{\ia}\}$ and $q=N\iq$.
There are at most $q$ centers per ideal by the order of
$\iq^{-1}J_{\ia}/J_{\ia}$. Use parameters
\[
 x_i=\xi_i+t_i/a_i,\qquad W=\prod_i(1+|t_i|),\qquad w=qW .
\]
Here $t_i$ are real integration variables.

\begin{lemma}\label{lem:cover}
If $Z>4^eD^2$ these charts cover the torus with $w\le4^e\sqrt Z$.
The parametrization is injective on $w\le\tfrac12\sqrt{Z/D}$,
including the lifts of a single center.
\end{lemma}
\begin{proof}
The lattice of $(b,xb-c)$ for $b\in O$, $c\in J_{\ia}$ has determinant
$1/A$, by its block triangular description. Minkowski with half sides
$2A^{-1/(2e)}\sqrt{a_i}$ and $2A^{-1/(2e)}/\sqrt{a_i}$ gives a
nonzero point. If $b=0$, then $0<Nc\le2^e/\sqrt{AX}<1/(AD)$, which
is impossible. For $\xi=c/b$ we have $q\le Nb$, so
\[
 qW\le\prod_i(\abs{b_i}+a_i\abs{x_i b_i-c_i})\le4^e\sqrt Z .
\]
If two small charts give the same point, their center difference
adjusted by a period lies in $(\iq\iq')^{-1}J_{\ia}$. If nonzero
its norm is at least $1/(ADqq')$. The parameters give at most
$WW'/X\le1/(4ADqq')$. Thus the centers and parameters agree.
\end{proof}

Choose the injective regions first, then partition the remainder
measurably using the first available chart and lift in a fixed
enumeration. Each integral of an absolute value may be enlarged to
the full covering range. When zero frequencies are extended to all
centers and all parameters, the added regions have
$w>\tfrac12\sqrt{Z/D}$.

\subsection{Poisson summation and the finite factor}
Let $L^\#=\{y:B(y,L)\subset O\}$. Testing the trace pairing also on
$O$-multiples shows that the Euclidean dual of $\iq L$ is
$\iq^{-1}J L^\#$. On the cosets of $\iq L$ the center phase is
constant since $B(L,L)\subset\ia$. The finite quotient has size
$q^m$ by local freeness. Transforming the Gaussian
$\exp(-\pi(1-\ii t_i)\norm{v_i}^2/a_i)$ gives
\begin{align}
 \Theta_L(\xi+t/a)
 &=\frac{X^{m/2}}{\covol(L)}\prod_i(1-\ii t_i)^{-m/2}
 \sum_{y\in\iq^{-1}J L^\#} S_\xi(y)
 \exp\left(-\pi\sum_i\frac{a_i B_i(y_i,y_i)}{1-\ii t_i}\right),
 \label{eq:poisson}\\
 S_\xi(y)&=q^{-m}\sum_{v\in L/\iq L}
 \ee\big(\Tr(\xi Q(v)+B(y,v))\big).\label{eq:finite}
\end{align}
Take the branch positive at the origin. The common factor extracted
from the coefficient integral, since $dx=dt/X$, is
\begin{equation}\label{eq:factor}
 A\sqrt D\,X^{m/2-1}/\covol(L).
\end{equation}
In what follows all main terms and errors are measured inside this
positive factor.

Locally at $\ip^b\Vert\iq$ divide $B$ by a generator of $\ia_\ip$.
Let $g$ be the product of the sizes of the kernels of these integral
matrices modulo $\ip^b$. Squaring \eqref{eq:finite} and differencing
by $h$ leaves a sum over this kernel alone. Indeed averaging the
linear character $\ee(\Tr(\xi B(h,v)))$ over $v$ gives zero unless
$B(h,L)\subset\iq\ia$, by the conductor and $O$-linearity.
Consequently
\begin{equation}\label{eq:gauss}
 \abs{S_\xi(y)}\le q^{-m/2}\sqrt g,\qquad
 g\le N(\iv(L)\ia^{-m}).
\end{equation}
An elementary divisor of valuation $b'$ contributes
$(N\ip)^{\min(b,b')}$ by Smith normal form. This uses no diagonal
splitting of quadratic lattices at dyadic primes.

\subsection{The zero frequency}
Extension to all center integrals gives the zero-frequency expression
\begin{equation}\label{eq:main}
 \mathcal J_m\mathfrak S,\qquad
 \mathcal J_m=\left(\frac{(2\pi)^{m/2}\exp(-2\pi)}
 {\Gamma(m/2)}\right)^e,\qquad
 \mathfrak S=\sum_{\xi\in K/J_{\ia}} S_\xi(0)\ee(-\Tr(\xi a)).
\end{equation}
Indeed Fourier inversion at 1 of the gamma density of shape $m/2$
and rate $2\pi$ evaluates the integral of
$(1-\ii t)^{-m/2}\ee(-t)$. In particular
$\mathcal J_m\ge(2^{-12}/m!)^e$. The real integrals converge absolutely.
So does the series by \eqref{eq:gauss} and
$\sum_{\iq}q^{1-m/2}=\zeta_K(m/2-1)<\infty$.

The series is the product of the densities
\begin{equation}\label{eq:density}
 \rho_\ip=\lim_{b\to\infty}P^{-b(m-1)}
 \#\{v\in L/\ip^bL:Q(v)-a\in\ip^b\ia\},\qquad P=N\ip .
\end{equation}
In fact, summing over conductors dividing $\ib$ and averaging
\eqref{eq:finite} over $L/\ib L$ gives exactly the normalized count
modulo $\ib\ia$, by orthogonality on $\ib^{-1}J_{\ia}/J_{\ia}$.
The Chinese remainder theorem factors it. First using prime powers,
then arbitrary finite sets of primes, gives the limits and product
by absolute convergence. At an odd prime with unimodular normalized
Gram, \eqref{eq:gauss} gives
\begin{equation}\label{eq:good}
 \abs{\rho_\ip-1}\le\sum_{b\ge1} P^{-b(m/2-1)}
 \le2P^{-3/2}<1/2 .
\end{equation}
The product over any such primes is at least $2^{-16e}$, using
$\log(1-x)\ge-2x$ for $0\le x\le1/2$ and
$\sum_\ip P^{-3/2}\le e\sum_{n\ge2}n^{-3/2}\le2e$.

\subsection{Scalar lifting, including ramified dyadic primes}
In local coordinates divide both polynomial and target by a generator
of $\ia_\ip$. If a solution of the resulting equation has least
partial derivative valuation $d$, then
\begin{equation}\label{eq:hensel}
 \rho_\ip\ge P^{-(2d+1)(m-1)} .
\end{equation}
Indeed keep the $m-1$ other coordinates fixed to precision $2d+1$,
varying them arbitrarily at every higher precision. The remaining
one-variable polynomial still has derivative of valuation $d$ at
the original coordinate and error of valuation $>2d$. Scalar Hensel
lifting supplies a root congruent to that coordinate modulo
$\ip^{d+1}$. Counting the choices gives \eqref{eq:hensel}.

For Theorem~\ref{thm:individual} take $\ia=O$. Write
$v=\ord_\ip\iv(L)$, $b_2=\ord_\ip(2)$, and $s_0=v+b_2$.
Suppose $s_0\ge1$. If $\ord_\ip a\le2v$, any local solution $x$
has derivative ideal $B(x,L_\ip)$ containing $2a$, so $d\le2s_0$.
Otherwise the local space is isotropic by the dimension-five theorem
over finite extensions of $\Q_p$ \cite[63:21]{OM}. Scale a nonzero
isotropic vector to a primitive integral vector. Its derivative has
valuation at most $v$, since multiplying the Gram by its adjugate
gives the determinant times the identity. The error in the target
has valuation $\ge2v+1$, so scalar lifting in a coordinate of least
derivative valuation gives a solution retaining that valuation.
This second construction works without assuming local representability.

Since $2d+1\le5s_0$, multiplying \eqref{eq:hensel} at these primes
and using $\prod P^{b_2}=2^e$ gives
\begin{equation}\label{eq:mainlower}
 \mathcal J_m\mathfrak S\ge c_{e,m}^{(0)}V^{-5(m-1)} .
\end{equation}
In particular the valuation of 2 has been included even at wildly
ramified places.

\subsection{The individual error estimate}
Still take $\ia=O$. Give the dual lattice the squared length
\[
 \mathcal R_t(y)^2=\sum_i a_i B_i(y_i,y_i)/(1+t_i^2).
\]
Locally the inverse Gram has entries in $\iv(L)^{-1}$. Writing
$B(y,y)$ in terms of the pairing column against a local basis uses
this inverse only once. Hence a nonzero $y\in\iq^{-1}J L^\#$ has
$0\ne B(y,y)\in\iv(L)^{-1}\iq^{-2}J^2$. It follows that
\[
 \mathcal R_t(y)\ge
 \sqrt e\left(\frac{X}{VD^2q^2\prod_i(1+t_i^2)}\right)^{1/(2e)}
 \ge s^{-1/e},\quad s=\frac{D\sqrt V\,w}{\sqrt X}.
\]
Here positivity, the ideal norm and the arithmetic-geometric mean
inequality were used in that order.

The Gaussian sum of $\exp(-\pi\mathcal R_t(y)^2)$ over nonzero
points is at most $U_l s^{1/4}\max(1,s^m)$. For $s\le1$, use shells
$[j,j+1)s^{-1/e}$, $j\ge1$. Disjoint balls of half the minimum
spacing give at most $(2j+3)^l$ points per shell. The exponential
series bounds the weight by $(l+1)!(js^{-1/e})^{-2l-2}$. Use
$2j+3\le5j$ and $\sum_{j\ge1}j^{-l-2}\le1+1/(l+1)$.
For $s>1$ use unit shells with at most $(2j+3)^l s^m$ points for
$j\ge0$. The same estimate for $j\ge1$ leaves room in $U_l$ for
the initial $3^l s^m$.

Counting at most $q$ centers per ideal gives
\begin{equation}\label{eq:int}
 \sum_\xi q^{-m/2}\int_{\R^e}
 \prod_i(1+t_i^2)^{-m/4} w^{1/4}\,dt
 \le 2^{em}\zeta_K(m/2-5/4)\le2^{em}5^e.
\end{equation}
Indeed each one-dimensional integral is at most
$2^{m/4}\int_\R(1+|t|)^{-m/2+1/4}dt\le2^m$.
The zeta exponent is at least $5/4$ and
$\zeta_K(z)\le\zeta(z)^e$ for real $z>1$.

On our cover $s\le4^eD\sqrt V$. Thus \eqref{eq:gauss} and
\eqref{eq:int} bound the nonzero frequencies inside \eqref{eq:factor}
by
\[
 2^{em}5^e\sqrt V\, U_l(D\sqrt V)^{1/4}
          (4^eD\sqrt V)^m X^{-1/8}.
\]
For the added zero-frequency regions use
$1\le w^{1/4}2^{1/4}(D/X)^{1/8}$ there. Their cost is at most
$2^{em}5^e\sqrt V\,2^{1/4}(D/X)^{1/8}$.
Together the two errors are bounded by
\[
 C_{e,m}D^{m+1}V^{m+1}X^{-1/8}.
\]
Under \eqref{eq:individual} this is smaller than half the lower bound
\eqref{eq:mainlower}. The coefficient is positive, completing the
proof of Theorem~\ref{thm:individual}.

\section{Small columns and local normalization}\label{sec:modules}

We now work toward Theorem~\ref{thm:B}. All constants may depend
effectively on $e$, on the finite data in the tree for $t=1$, and
on indicated slack parameters. We use $D$ sufficiently large.
It will suffice to assume initially that the lattice $L$ passes
all tests through $C_eD$ for a suitable constant. We construct
a sublattice for each target $a$, keeping a fixed diagonal block
available for the Fourier estimate.

\subsection{Small representatives and ideal boxes}
We use the projected-shortest basis estimate of
\cite[Lemma~2.1]{ChenR}. In dimension $n$, writing $h_i$ for the
orthogonalized lengths, one has size-reduction coefficients at most
$1/2$ in modulus, $h_{i+1}\ge\sqrt3\,h_i/2$, covering radius at most
$(\sum h_i^2)^{1/2}/2$, and a dual vector of length $1/h_n$.
In particular $h_i\asymp_n\lambda_i$ for the successive minima.
Indeed the first $i$ basis lengths are $O_n(h_i)$, and among $i$
independent short vectors one projects nontrivially off the first
$i-1$ basis vectors, where the shortest projected length is $h_i$.

Every residue class modulo an integral ideal $\ib$ has a totally
positive representative $b$ with
\begin{equation}\label{eq:small}
 Nb\le (4e\,2^e)^e D\,N\ib.
\end{equation}
The dual $\ib^{-1}J$ has minimum at least $\sqrt e(DN\ib)^{-1/e}$
by norms. The preceding estimate gives covering radius at most
$R_0=e2^e(DN\ib)^{1/e}$. Approximate $2R_0\one$ by the required coset.

\begin{corollary}[A criterion given five vectors]\label{cor:given}
Suppose $L$ contains five independent vectors with full determinant
ideal $\iv_5$ of norm $V_5$. Put
\[
 B_0=(4e\,2^e)^e D(2^eV_5)^5,\qquad V_*=2^e V_5 B_0 .
\]
It suffices for universality to test through the maximum of $B_0$
and the two bounds in \eqref{eq:individual} evaluated at $V=V_*$
for $m=5,6$.
\end{corollary}
\begin{proof}
Use the construction of \cite[Theorem~10.2]{KMVY}. Given $a$, choose
$b\equiv a\bmod(2\iv_5)^5$ by \eqref{eq:small}, so $Nb\le B_0$.
Adjoin a representative $y$ of $b$ to the free module on the five
vectors. If dependent, it gives a possibly nonfree enlargement with
determinant norm at most $V_5$. Otherwise orthogonal projection gives
determinant norm at most $2^eV_5 Nb$.

Outside $2\iv_5$, \eqref{eq:good} on the original module gives local
solubility by compactness. At the remaining primes write
$v=\ord_\ip\iv_5$, $s_0=v+\ord_\ip(2)$. For $\ord_\ip a\ge2v+1$
use the primitive zero in the original module. Otherwise
$\ord_\ip(2b)\le2s_0$ and $5s_0>4s_0$, so Hensel at 1 solves
$bz^2=a$, giving the local vector $zy$. Apply
Theorem~\ref{thm:individual} to the enlarged module for targets
above the tests.
\end{proof}

Combining Corollaries~\ref{cor:five} and \ref{cor:given} gives
$B_0\ll D^6$,
$V_*\ll D^7$ and the coarse exponent
$8\max_{m=5,6}\{m+1+7(m+1+5(m-1))\}=1848$. We now use the
additional directions to keep the cost of the determinant much
smaller. The next estimate for translated ideal boxes complements
the dual lattice count in \cite[\S3.1]{ChenR}.

\begin{lemma}\label{lem:box}
In a translate of a fractional ideal $I$ the number of points in a
box of product of half lengths $B_0$ is
\[
 \ll_e 1+\sqrt{Dz}+\sqrt D\,z,\qquad z=B_0/(D\,NI).
\]
\end{lemma}
\begin{proof}
Scale the box to the unit cube. The scaled lattice has covolume
$1/(\sqrt D\,z)$ and first minimum $\gg_e(Dz)^{-1/e}$ by the norm
of an element. Its dual, obtained by the inverse scaling from
$I^{-1}J$, has minimum $\gg_e z^{1/e}$, so the last minimum is
$\ll_e z^{-1/e}$. Counting possible basis coefficients from the last
backwards gives at most $\prod_i(1+O_e(1)/h_i)$ points, independently
of translation. If $k$ minima are at most 1, this is
$\ll_e\prod_{i\le k}\lambda_i^{-1}$. The first minimum bounds this
product by $O_e((Dz)^{k/e})$. Using the covolume and bounding the
last $e-k$ minima from above gives also $O_e(\sqrt D\,z^{k/e})$.
For $z\le1$ use the first if $k\le e/2$ and the second otherwise.
For $z\ge1$ use the second.
\end{proof}

\subsection{Choosing the columns}
Use Lemma~\ref{lem:old} at the stopping field. Diagonalize the
selected old block over $F$ and clear denominators, giving orthogonal
vectors $u_i\in L$ with $Q(u_i)=c_i\in\OF^+$. These choices are from
a finite list of Grams. Its rank $r$ is four, or three with space
isotropic at all finite places even after extension to $K$. If $e$
is odd or $K$ primitive then $r=4$ (all possible $f$ are odd in
the first case, and $f=1$ in the second).

Use Proposition~\ref{prop:new} to take four new representatives for
$r=4$ or six for $r=3$, independent modulo the old span. In the
latter case $f\ge2$. Project off the old space and multiply by a
fixed positive integer clearing the denominators $2c_i$ of the
projection. The resulting vectors $v_j$ lie in $L$. Projection
decreases all real lengths, so $NQ(v_j)\ll\sqrt D$.

Let $S$ consist of the primes of $K$ over a fixed finite set of
rational primes containing 2 and the supports of the old coefficients
and clearing factors. The residue sizes, number of places in $S$,
and valuations of the old determinant there are bounded. Choose an
integer $C$ exceeding twice each of these determinant valuations
plus four. Locally the old lattice represents every target of
valuation at least $C$. For an isotropic space use the primitive
zero argument of Section~\ref{sec:individual}. For an anisotropic
quaternary space, adjoining the negative target makes the space
isotropic in dimension five, so a nonzero target is represented over
the field. A primitive integral vector has value of valuation at most
twice the determinant valuation, since otherwise lifting to zero
would preserve primitivity. Writing a field vector as a primitive
one times a power of a uniformizer shows that a representation of a
target of valuation $\ge C$ is integral.

Fix $a\in O^+$. Choose $b\in O^+$ congruent to $a$ at all places
of $S$ to one precision exceeding $2(C+\max_{\ip\in S}\ord_\ip 2)+2$.
The modulus has bounded norm, so \eqref{eq:small} gives $Nb\ll D$.
Take $y\in L$ representing $b$. If $y$ is independent of the chosen
columns, append its cleared projection off the old space as the last
$v_j$. In either case $y$ belongs to the resulting $K$-space.
With $s$ new columns and $m=r+s$, define $u'_j$ by the following table,
so that $NQ(v_j)\ll D^{2u'_j}$. Here $u'_j$ is a numerical weight,
distinct from the old vector $u_i$.
\[
\begin{array}{ccccl}
 \toprule
 r&s&m&\text{initial weights}&\text{additional weight}\\
 \midrule
 4&4&8&4\times(1/4)&\text{none}\\
 4&5&9&4\times(1/4)&1/2\\
 3&6&9&6\times(1/4)&\text{none}\\
 3&7&10&6\times(1/4)&1/2\\
 \bottomrule
\end{array}
\]

\subsection{The module for a target}\label{sec:local}
Start with the free module
$\bigoplus_i O u_i\perp P_0$, where $P_0=\sum_j O v_j$.
Leave it unchanged outside $S$. For $\ip\in S$ put $w_\ip=\ord_\ip a$.
When $w_\ip<C$, enlarge the local module by $O_\ip y$.
Scalar lifting at 1 for $b z^2=a$ applies because the initial error
has valuation $>2\ord_\ip(2b)$. This gives a representation by $zy$
with bounded derivative valuation, by pairing with itself.

When $w_\ip\ge C$ and $r=3$, leave the module unchanged and use a
primitive old zero for lifting. For $w_\ip\ge C$ and $r=4$ let $n_\ip$
be the least valuation of a nonzero value of $Q$ on $(P_0)_\ip$.
It equals the minimum coefficient valuation of the polynomial, by
evaluation on basis vectors and their pairwise sums. Define
\[
 d_\ip=2\max\left(0,\left\lfloor
 \frac{\min(w_\ip,n_\ip)-C}{2}\right\rfloor\right)
\]
in this case and $d_\ip=0$ elsewhere. Multiply the old local module
by $\pi^{d_\ip/2}$ for a local uniformizer $\pi$. Set
\begin{equation}\label{eq:normalize}
 \ic=\prod_\ip\ip^{d_\ip/2},\qquad \ia=\ic^2,\qquad
 A=N\ia,\qquad X=Na,\qquad Z=X/A .
\end{equation}
The prescriptions glue to a lattice $M\subset L$ in the chosen
space. Indeed they differ from the initial lattice at finitely many
places and lie between a common multiple and a fractional multiple
of it, so one can use the Chinese remainder theorem on the finite
quotient. We have $a\in\ia$, $Q(M)\subset\ia$ and $P_0\subset M$.
From any initial new column it follows that $1\le A\ll D^{1/2}$.

Consider a high place in $S$ for $r=4$. Divide target and polynomial
in the prescribed local basis by $\pi^{d_\ip}$. The old polynomial
is restored, $w'=w_\ip-d_\ip\ge C$, and $n'=n_\ip-d_\ip\ge0$
satisfies $\min(w',n')\le C+1$. For $w'\le C+3$ the old block gives
a solution with bounded derivative valuation by self-pairing.
Otherwise take a new value of valuation $n'$, multiplying its vector
by a power of $\pi$ so the new valuation is $C$ or $C+1$.
The difference from the normalized target has that same valuation.
Represent it by the old block, again with bounded derivative.
This accounts for every high place, including an anisotropic old
quaternary space. By \eqref{eq:hensel} the densities \eqref{eq:density} for
the ideal in \eqref{eq:normalize} are bounded below at all places of
$S$ by a fixed positive number.

Outside $S$ a nonsingular ternary subform of the old block over the
odd residue field contains a hyperbolic plane. In coordinates with
plane term $xy$, one can choose $x\ne0$ and all coordinates except
$y$ arbitrarily, then solve uniquely for $y$. The solutions are
nonsingular, so lifting gives density at least $1-P^{-1}$. Away
also from the determinant of $P_0$ use \eqref{eq:good}. Hadamard
bounds that determinant norm by $O(D^{2\sum_j u'_j})$. For every
$\nu>0$ the product of the remaining $1-P^{-1}$ is $\gg_\nu D^{-\nu}$.
Indeed for large $P$ use $1-P^{-1}\ge P^{-\nu'}$ with $\nu'$ as
small as needed, treating bounded residue sizes separately.
We have proved for the coefficient of $M$ normalized by
\eqref{eq:factor} that
\begin{equation}\label{eq:strongmain}
 \mathcal J_m\mathfrak S\gg_\nu D^{-\nu}.
\end{equation}

\subsection{Separating the old coordinates}
Let $P$ now denote the intersection of $M$ with the new space and put
\[
 M_0=\bigoplus_i\ic u_i\ \perp\ P .
\]
The index $[M:M_0]$ is bounded. The only possible contribution is at
places with $w_\ip<C$ in $S$. There old projection modulo the old
module has kernel $(M_0)_\ip$ and denominators dividing the fixed
$2c_i$, by integrality of pairings with $u_i$. Thus $\Theta_M$ is a
bounded sum over cosets $z+M_0$, $z\in M$. In Poisson summation on
such a coset replace $v$ by $z+v$ in \eqref{eq:finite}, summing over
$M_0/\iq M_0$. The real Gaussian is unchanged. After removing constant
phases, the finite sum factors into old coordinates and the new
space, because
\[
 Q(z+v)=Q(z)+B(z,v)+Q(v).
\]
Each nonconstant term belongs to $\ia$ on $M_0$. There is a factor
$[M:M_0]^{-1}$ relative to \eqref{eq:factor} for $M$. At frequency
zero the average over the cosets equals the finite factor for $M$,
by averaging the periodic character first on $M/\iq M_0$ and then
on $M/\iq M$. We use \eqref{eq:strongmain} for $M$ itself.

\section{Counting the allowed frequencies}\label{sec:frequencies}
On the cover of Lemma~\ref{lem:cover} put
\begin{equation}\label{eq:weights}
 R=qW/\sqrt Z,\quad a_0=\min(\log_D A,1/2),\quad
 u_j^*=u'_j-a_0/2,\qquad U=\sum_{j=1}^s u_j^* .
\end{equation}
In \eqref{eq:weights} truncating the exponent costs only a bounded
factor since $A\ll D^{1/2}$. We have $A\asymp D^{a_0}$, $R\le4^e$
and $a_0=0$ for $r=3$.
The normalized determinant
\[
 \iv_0=(\det(B(v_j,v_k))_{j,k\le s})\ia^{-s}
\]
is integral, with $N\iv_0\ll D^{2U}$ by Hadamard.

\subsection{Kernel and support}
Let $g$ be the kernel size modulo $\iq$ of the Gram on $P$ divided
locally by a generator of $\ia$. The new finite factor is bounded
by $q^{-s/2}\sqrt g$ by differencing, also on a shifted module.
For a fixed center and shift, translating the finite sum by a member
of this kernel multiplies it by a constant phase. For any frequency
on the support that phase must be 1. Dividing the conditions for two
frequencies shows that the difference of their linear characters
annihilates the kernel.

In local module bases the linear coefficients are in
$\iq^{-1}J/J$, a free rank-one module over $O/\iq$ after choosing
local generators. The additive trace pairing with $O/\iq$ is perfect.
Under these identifications the kernel annihilator is the image of
the transposed normalized Gram. Indeed inclusion follows by pairing,
and both groups have size $q^s/g$ by Smith form and duality.
The primitive center contributes a unit multiple, which does not
change this image.

Record a new dual vector $y$ by the $s$ coordinates $B(y,v_j)$
in $\iq^{-1}J$. These determine it since $P_0$ spans the new space.
Let $\mathcal H\subset(\iq^{-1}J)^s$ be the full preimage modulo $J$
of the preceding image restricted to $v_1,\ldots,v_s$. Its index
is at least $g$ since restriction cannot increase cardinality.
Its reduction contains the image for $P_0$, obtained by restricting
both arguments. A nonempty support lies in a translate of
$\mathcal H$. The translate need not contain zero, especially at 2.

Project $\mathcal H$ onto the first coordinate, then project the
kernel onto the second, and so on. Each successive image is an ideal
$\ih_j\iq^{-1}J$ containing $J$. With $h_j=N\ih_j$ and
$\id=\gcd(\iq,\iv_0)$, we have
\begin{equation}\label{eq:indices}
 g\le\prod_{j=1}^s h_j\le N\iv_0,\qquad \ih_j\mid\id .
\end{equation}
Indeed the product is the index by successive projection. Locally
its valuation as an ideal index (the module length) is at most
the valuation of $\iv_0$, by the image inclusion and Smith form.
Each section length is bounded by this sum and by $\ord_\ip\iq$.
Moreover, the product of the first $k$ indices is the index of the
projection onto the first $k$ coordinates. Restricting both arguments
to these $k$ columns gives
\begin{equation}\label{eq:prefix}
 \prod_{j\le k}h_j
 \le N\big((\det(B(v_i,v_j))_{i,j\le k})\ia^{-k}\big)
 \ll D^{2\sum_{j\le k}u_j^*}.
\end{equation}

\subsection{Gaussian boxes}
In a ball $\mathcal R_t(y)\le J_0$, $J_0\ge1$, the product of the
half lengths for coordinate $B(y,v_j)$ is at most
\[
 2^{e/2}J_0^e W\sqrt{NQ(v_j)}/\sqrt X
\]
by Cauchy--Schwarz at each embedding. After fixing previous coordinates
each nonempty section lies in a translate of $\ih_j\iq^{-1}J$.
The parameter $z$ in Lemma~\ref{lem:box} is thus
$\ll J_0^e R D^{u_j^*}/h_j$. Distribute the factor $\sqrt g$
using \eqref{eq:indices}, putting $\sqrt{h_j}$ into each count and
using $h_j\ge1$ in the last term. Summing shells against the Gaussian
absorbs every fixed power of $J_0$. The new sum in absolute value,
after extracting $q^{-s/2}$, is at most a constant times
\begin{equation}\label{eq:newbound}
 \prod_{j=1}^s
 \left(\sqrt{h_j}+D^{(1+u_j^*)/2}R^{1/2}+D^{1/2+u_j^*}R\right).
\end{equation}

An old dual coefficient relative to $u_i$ lies in
\begin{equation}\label{eq:oldideal}
 I_i=(2c_i)^{-1}\ic^{-1}\iq^{-1}J,\qquad
 NI_i\asymp(\sqrt A\,qD)^{-1}.
\end{equation}
Its box has product of half lengths $\ll J_0^e W/\sqrt X$.
Thus $z\ll J_0^e R$. The normalized old kernel is bounded since
$\ic^2=\ia$. Lemma~\ref{lem:box} and $R\le4^e$ give, after extracting
$q^{-1/2}$, the individual Gaussian bound
\begin{equation}\label{eq:oldbound}
 \ll 1+\sqrt{DR}+\sqrt D\,R\ll(1+DR)^{1/2}.
\end{equation}

A nonzero dual vector has a nonzero old coefficient or a nonzero
new pairing coordinate. Compare the boxes at its actual radius
with the minimum possible norms $NI_i$ or $1/(qD)$, respectively,
without restricting to support. It follows that
$\mathcal R_t(y)^e D R D^{\max_j u_j^*}\gg1$. In particular, for
fixed $\eta>0$, the range
\begin{equation}\label{eq:tiny}
 R<D^{-1-\max_j u_j^*-\eta}
\end{equation}
contributes $O_{\eta,L_0}(D^{-L_0})$ to the nonzero frequencies for
every $L_0>0$. Indeed half the Gaussian gives
$\exp(-cD^{2\eta/e})$. The remaining half satisfies the same box
estimates with polynomial cost in $D$, and
$\sum_{\iq}q^{1-m/2}\int_{\R^e}W^{-m/2}dt$ converges. This bound
is uniform even for unbounded $X$.

\section{The direct polynomial criterion}\label{sec:direct}

\begin{proposition}\label{prop:plain}
For sufficiently large $D$ in fixed degree, $T(K)\ll_{e,\eps}D^{5+\eps}$.
\end{proposition}

\subsection{Summing the conductors}
Put $\sigma=m/2-2$ and fix a small $\nu>0$. We use
$\#\{\iq:N\iq\le Y\}\le\zeta(1+\nu)^eY^{1+\nu}$.
An ideal of norm $n$ has at most $\tau(n)^e\ll_{e,\nu}n^\nu$
ideal divisors, where $\tau$ is the integer divisor function.
Indeed at most $e$ primes lie above each rational prime. The last
bound follows by absorbing $b+1$ in $p^{\nu b/e}$ for large $p$
and taking a finite constant for each smaller prime. For a related use of
divisor counts with bounded products in the codifferent see
\cite[\S2]{ChenR}.

Take dyadic ranges of $q$ and $W$ on the cover outside
\eqref{eq:tiny}. We use their typical sizes in bounds up to constants.
The range in $t$ has volume $O_e(W(1+\log W)^{e-1})$ by subdividing
the $1+|t_i|$ dyadically. The absolute archimedean weight in
\eqref{eq:poisson} is $\ll W^{-m/2}$. After extracting $q^{-m/2}$
from the finite sums the common bound for the sum and integral
in a range, before the remaining frequency factors, is
\begin{equation}\label{eq:common}
 (DX)^{O_e(\nu)} Z^{-\sigma/2}R^{-\sigma} W^{-1}.
\end{equation}
Indeed the powers are $q^2 W(qW)^{-m/2}$, counting at most $q$
centers per ideal. Logarithms, including the number of ranges, are
absorbed in the small powers. With $\id=\gcd(\iq,\iv_0)$ fixed,
divisibility gives a further factor $(N\id)^{-1}$ by counting ideals
after division by $\id$. The number of choices of $\id$ is
$\ll_\nu D^{O(\nu)}$.

For later use, if we retain a saving $(N\id)^{-(1-\delta)}$ with
$0\le\delta\le1$, a subset $I_0$ of $k$ choices of $\sqrt{h_j}$ in
\eqref{eq:newbound} costs
\begin{align}
 (N\id)^{-(1-\delta)}\prod_{j\in I_0}\sqrt{h_j}
 &\ll D^{H(k,\delta)},\label{eq:H}\\
 H(0,\delta)&=0,\qquad
 H(k,\delta)=U\max\{0,1-2(1-\delta)/k\}\quad(k>0).\notag
\end{align}
For $k>0$ use $N\id\ge\max_{I_0}h_j\ge(\prod_{I_0}h_j)^{1/k}$
and $\prod_{I_0}h_j\ll D^{2U}$. This is pointwise, so the section
indices need not be fixed in the summation.

The added zero-frequency tail of \eqref{eq:main} can be bounded
separately. By \eqref{eq:gauss} its kernel factor is $O(D^U)$,
since $M$ contains $\bigoplus_i\ic u_i\perp P_0$ and enlargement
decreases the determinant norm. On $qW>\tfrac12\sqrt{Z/D}$ insert
the majorant $(2qW\sqrt{D/Z})^{\sigma-\nu}$ for 1. The remaining
ideal sum has exponent $1+\nu$ and the real weight is $W^{-2-\nu}$.
The tail is
\begin{equation}\label{eq:tail}
 \ll_\nu D^{U+\sigma/2}Z^{-\sigma/2+\nu/2}.
\end{equation}
For $X\ge D^4$ this saves a fixed power of $D$ for all four types.
Indeed $U\le2$, $a_0\le1/2$ and $\sigma\ge2$.

\subsection{Checking the direct exponent}
Write $X=D^p$ and $R=D^{-\rho}$ up to bounded factors. In the
direct estimate take $\delta=0$, drop $W^{-1}$, and use
\eqref{eq:oldbound} for each old coordinate. Equations
\eqref{eq:newbound}, \eqref{eq:common} and \eqref{eq:H} give,
apart from arbitrarily small powers, the exponent
\begin{align}
 F(p,\alpha,\delta,E;I_0)
 ={}&\sigma\big(\rho-(p-a_0)/2\big)+\alpha(1-\rho)_+
       +E+H(k,\delta)\notag\\
 &+\sum_{j\notin I_0}
 \max\left\{\tfrac12+u_j^*-\rho,\ (1+u_j^*-\rho)/2\right\},
 \label{eq:budget}
\end{align}
where here $\alpha=r/2$ and $E=0$. The two arguments $\delta,E$
will also express the effect of averaging in the next section.
We write $z_+=\max(0,z)$.

For fixed subset this function is convex in $(a_0,\rho)$, being
affine plus maxima of affine functions. Up to $O(\eta)$ in the
exponent from \eqref{eq:tiny} and bounded multiplicative constants,
the region is
\begin{equation}\label{eq:vertices}
 0\le a_0\le1/2,\qquad 0\le\rho\le1+\max_j u_j^* ,
\end{equation}
with $a_0=0$ if $r=3$. The upper endpoint in $\rho$ is affine in
$a_0$. Thus evaluate at the endpoints in $a_0$, and both endpoints
in $\rho$ there. For fixed $k$, drop the $k$ smallest weights since
each retained term increases with the weight. In particular, writing
$u=1/4-a_0/2$, $b=1$ if the last column was appended and $b=0$
otherwise, the final sum for $k<s$ is
\[
 (s-k-b)M(u)+b M(u+1/4),\quad
 M(x)=\max\{1/2+x-\rho,(1+x-\rho)/2\}.
\]
For $k=s$ the sum is zero. Substitution gives
\[
\begin{array}{c|rrrr}
 (r,s)&(4,4)&(4,5)&(3,6)&(3,7)\\ \hline
 \max F(5,r/2,0,0;I_0)&0&-1/4&-1/4&-1/2
\end{array}
\]
over $0\le k\le s$ and these vertices. For example the first zero
occurs at $a_0=\rho=k=0$, giving $-5+2+4(3/4)=0$.

For $X\ge D^{5+\eps}$ we gain $(X/D^5)^{-\sigma/2}$ relative to
the table. First choose $\eta$ and then $\nu$ sufficiently small in
terms of $e,\eps$. Since $X=D^5(X/D^5)$, this gain absorbs
$D^{O(\eta)}(DX)^{O_e(\nu)}$ and gives $o(D^{-\nu})$ uniformly in
$X$. Together with \eqref{eq:tiny} and \eqref{eq:tail} the error is
smaller than \eqref{eq:strongmain} for sufficiently large $D$.
Thus $M$, hence $L$, represents $a$. The preliminary tests through
$C_eD$ lie below the proposed cutoff for sufficiently large $D$.
This proves Proposition~\ref{prop:plain}.

\section{A fourth moment over the numerators}\label{sec:moment}

We improve only the treatment of the old coordinates. A fourth
power detects a congruence between two sums of two squares. The
archimedean sizes force each exact sum to have few representations,
even when the dual ideal is nonprincipal.

\subsection{Completing a square away from the fixed primes}
Write $\iq=\iq_S\iq_g$ with $\iq_S$ supported on $S$ and
$\iq_g$ prime to $S$, and put $B_S=N\iq_S$, $q_g=N\iq_g$.
The Chinese remainder theorem describes the centers of conductor
$\iq$ by independent primitive local numerators, since their group
of possible residues is $\iq^{-1}J_{\ia}/J_{\ia}$ and exact conductor
requires a generator in each local component. Fix the numerator
on $\iq_S$, the parameter vector $t$ and the coset of $M_0$.

Consider one old coordinate $Q(xu_i)=cx^2$, $c=c_i$, and extract
$q^{-1/2}$ from its finite factor. For $\ip^b\Vert\iq_g$ we have
$\ic_\ip=O_\ip$, the translate is integral, and $2c$ is a unit.
Choose a generator $\lambda$ of $\ip^{-b}J_\ip/J_\ip$ so that
the local character on $O_\ip/\ip^b$ is primitive. In this
trivialization write the center as $u\lambda$ with $u$ a unit
and the linear term for a physical dual coefficient $\xi\in I_i$
as $\lambda z=2c\xi$ modulo $J_\ip$.
Translating the finite variable removes the integral shift,
leaving at most a phase independent of $u$ and a common phase
independent of $\xi$. Explicitly the shifted polynomial
$uc(x+h)^2+zx$ becomes $ucx^2+zx-zh$ after translation.
Now
\[
 ucx^2+zx=uc\left(x+\frac{z}{2uc}\right)^2
                      -u^{-1}\frac{z^2}{4c}.
\]
The complete quadratic sum after normalization has modulus one
by differencing with trivial kernel, and is independent of $\xi$.
The bad part is bounded by a constant after the same extraction,
independently of the good numerator. Thus up to a common phase
the sum over $\xi\in I_i$ has coefficients independent of the good
numerators, bounded in modulus by a constant times the Gaussian.
Its remaining phases are linear in the inverse good numerators.

\subsection{Counting the fourth moment}
Denote that extracted one-coordinate sum by $F_i$. Average $|F_i|^4$
over good unit numerators. Inversion permutes the units. Enlarge
the sum of absolute fourth powers to \emph{all} residues modulo
$\iq_g$, using the same phase formula. This costs a factor
$q_g/\varphi_K(\iq_g)\ll_{e,\nu}q_g^\nu$, by separating small
residue sizes as in Section~\ref{sec:local}. Orthogonality imposes
\begin{equation}\label{eq:four}
 \Delta=\xi_1^2+\xi_2^2-\xi_3^2-\xi_4^2\in\iq_g I_i^2 .
\end{equation}
Indeed locally $\lambda$ generates $\ip^{-b}J_\ip$ and $2c$ is a
unit. The congruence on the four $z$'s is divisibility of their
signed sum of squares by $\ip^b$. Multiplying back by
$(\lambda/(2c))^2$ gives precisely \eqref{eq:four} at this place,
and membership in $I_i^2$ is automatic elsewhere. No completion
of squares at dyadic places has been used.

Fix a Gaussian box of radius $J_0\ge1$ as in \eqref{eq:oldideal},
and abbreviate $I=I_i$. For any $\beta\in K$ the number of pairs
$x,y\in I$ in that box solving $x^2+y^2=\beta$ is
\begin{equation}\label{eq:two}
 \ll_{e,\nu} D^\nu(1+J_0)^{O_e(1)}
\end{equation}
on our cover, with the fixed old data understood. For zero the pair
is zero. Otherwise in $E=K(\ii)$ the two integral ideals
$(x\pm\ii y)(I\OO_E)^{-1}$ multiply to $(\beta)(I\OO_E)^{-2}$
of absolute norm
\[
 \left(\frac{N\beta}{(NI)^2}\right)^2
 \ll (1+J_0)^{4e}D^4 R^4.
\]
Indeed $N\beta\ll J_0^{2e}W^2/X$ and
$NI\asymp(\sqrt A\,qD)^{-1}$. Count ideal divisors in degree $2e$
with suitably smaller slack. Two generators for the same first
ideal with the same $\beta$ differ by a unit of relative norm one.
Every conjugate of this unit has modulus one, so it is a root of
unity by Kronecker's theorem, with boundedly many choices in degree
$2e$. This proves \eqref{eq:two} without a regulator factor.

The product of the half lengths for $\Delta$ is
$\ll J_0^{2e}W^2/X$. Applying Lemma~\ref{lem:box} to $\iq_g I^2$
gives $z\ll J_0^{2e}D R^2/q_g$, and hence at most
\[
 \ll (1+J_0)^{O_e(1)}
 \left(1+\frac{DR}{\sqrt{q_g}}+\frac{D^{3/2}R^2}{q_g}\right)
\]
possible differences. Choose $\xi_1,\xi_2$ by the old box count,
then $\Delta$, then $\xi_3,\xi_4$ by \eqref{eq:two}. Grouping by
the largest Gaussian radius in the quadruple sums all polynomial
shell costs. Consequently
\begin{equation}\label{eq:moment}
 \operatorname{Avg}_{u}\abs{F_i}^4
 \ll_\nu (DX)^\nu(1+DR)
 \left(1+\frac{DR}{\sqrt{q_g}}+\frac{D^{3/2}R^2}{q_g}\right).
\end{equation}

H\"older's inequality on the same probability space, with an
additional constant factor 1 if $r=3$, bounds the average of the
product of the $r$ absolute values by the two parentheses to power
$\alpha=r/4$, times $(DX)^{O(\nu)}$. Use \eqref{eq:newbound}
pointwise for the new part. This estimates the full frequency sum.
For its nonzero part subtract the zero frequency and use the
triangle inequality. The same majorants cover that term by
\eqref{eq:gauss} and \eqref{eq:indices}. Here the subtraction is
only needed outside \eqref{eq:tiny}. In integrating, we first
enlarge the integral of the absolute value from the chosen pieces
to \emph{all} centers of the conductor and the whole relevant
$t$-range. The averaging therefore always uses complete sets of
numerators.

\subsection{The refined exponent}
In each dyadic range underlying \eqref{eq:common} separate both
$\iq_S$ and $\id=\gcd(\iq,\iv_0)$. Their possible numbers are
$(DX)^{O_e(\nu)}$, by bounded prime support and the divisor estimate.
Divisibility of $\iq$ gives a saving of
$N(\lcm(\iq_S,\id))^{-1}$. On substituting
$q_g=\sqrt Z R/(WB_S)$ into the last parenthesis in
\eqref{eq:moment} raised to $\alpha$, the three terms contribute
$(WB_S)^\delta D^E$ up to constants, where
\begin{equation}\label{eq:terms}
 (\delta,E)\in\left\{(0,0),\
 \left(\frac\alpha2,\alpha\left(1-\frac\rho2-\frac{p-a_0}4\right)\right),\
 \left(\alpha,\alpha\left(\frac32-\rho-\frac{p-a_0}2\right)\right)
 \right\}.
\end{equation}
Since $0\le\delta\le1$, the factor $W^\delta$ is covered by
$W^{-1}$ in \eqref{eq:common}. Also
$N(\lcm(\iq_S,\id))\ge B_S^\delta (N\id)^{1-\delta}$.
Thus we retain precisely the saving needed in \eqref{eq:H}, even
if the two ideals share primes. The exponent is bounded by
\eqref{eq:budget} with $\alpha=r/4$ and \eqref{eq:terms}.

For $p=4$ in the type $(4,5)$, when $\delta=1$, $k=1$ and the
omitted column is among the first four, replace $H$ by
$\sum_{j\le4}u_j^*$ using \eqref{eq:prefix} and $h_j\ge1$.
This is an affine upper bound throughout the region. In this case
check separately omission of the last column. All other entries
use the same endpoint computation as the direct proof. For clarity
the full table gives maxima of \eqref{eq:budget}, with the extra
bound used only in the last column.
\begin{equation}\label{eq:table}
\begin{array}{cc|ccc}
 r&s&\text{direct},\ p=5&\text{moment},\ p=21/5&\text{moment},\ p=4\\ \hline
 4&4&0&-1/5&0\\
 4&5&-1/4&-1/10&0\\
 3&6&-1/4&0&\text{--}\\
 3&7&-1/2&-1/20&\text{--}
\end{array}
\end{equation}
More explicitly, for each endpoint pair in \eqref{eq:vertices},
take $k=0,\ldots,s$ and each pair in \eqref{eq:terms}, and use
the displayed formula with $M(u)$ in Section~\ref{sec:direct}.
When separately dropping the last column use $4M(u)$ and the
uncapped $H$. The critical term for $(3,6)$ has
$\rho=k=\delta=0$ and equals $21/4-5p/4$. The companion program
also enumerates all subsets and intermediate points by rational
arithmetic.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Use $p_0=21/5$, or $p_0=4$ when only $r=4$ is needed.
For $X\ge D^{p_0+\eps}$ the affine terms in \eqref{eq:terms}
are nonincreasing in $p$, so the gain relative to the table is at
least the factor $(X/D^{p_0})^{-\sigma/2}$ in the upper bound.
As in Proposition~\ref{prop:plain}, choose $\eta,\nu$ small enough
to make the integrated error $o(D^{-\nu})$, including
\eqref{eq:tiny} and \eqref{eq:tail}. In particular the chart condition
$Z>4^e D^2$ holds for large $D$. The positive main term
\eqref{eq:strongmain} forces representation of every target above
the cutoff. Those below or at it, including the preliminary values,
are assumed represented. Taking $\eps=1/20$ gives $17/4$.

For effectivity one may use rational slack throughout. The finite
tree, local data and clearing factors are computable. All small-power
losses above come from integer divisor estimates, convergent series
with explicit majorants, or logarithms bounded by small powers.
The slopes in \eqref{eq:budget} and \eqref{eq:terms} are bounded
on the finite list of types. Thus one can choose rational losses
with strict remaining power saving and compare the resulting
constants with \eqref{eq:strongmain}. This gives a terminating
choice of the discriminant cutoff. No lower bound for a varying
$L$-value, class number or regulator is used.
\end{proof}

\section{Squarefree points of trace one}\label{sec:sieve}

Write $n=e-1$, $Y=\sqrt D$, and let $\mathcal S$ be the open
simplex $\sum_i x_i=1$, $x_i>0$, with induced Euclidean volume.
Assume the hypotheses of Theorem~\ref{thm:C}. We count
$\gamma=\delta a$ in $\mathcal S$ with $a\in O$ and
$a\notin\ip^2$ at every prime ideal. For a rational prime $p$
let $\kappa_p$ be the fraction of the slice
\[
 \{a\in O/p^2O:\Tr(\delta a)=1\bmod p^2\}
\]
avoiding $\ip^2$ for all $\ip\mid p$.

\begin{proposition}\label{prop:sieve}
The product $\prod_p\kappa_p$ is bounded below by a positive constant
depending only on $e$. For a fixed full-dimensional polytope
$\Omega\subset\mathcal S$ the count of these squarefree points in
$\Omega$ is
\begin{equation}\label{eq:asymp}
 \frac{Y\,\vol_n(\Omega)}{t\sqrt e}\prod_p\kappa_p+o(Y).
\end{equation}
For a fixed bounded full-dimensional polytope $\Omega_0$ about zero
in the trace-zero hyperplane and
\[
 \rho=C_*(\log D)^{-1/n},\qquad \Omega_\rho=e^{-1}\one+\rho\Omega_0,
\]
the count in $\Omega_\rho$ is $\gg Y/\log D$ for a sufficiently
large fixed $C_*$. All estimates are uniform for the given separation
data and index bound.
\end{proposition}

\subsection{The affine lattice}
The trace on $J$ is onto $\Z$ because 1 is primitive in $O$.
Its kernel $\Lambda$ has covolume $\sqrt e/Y$ since consecutive
trace planes have spacing $1/\sqrt e$. Its dual in the trace-zero
hyperplane is $\Pi O$. Indeed each integral functional on the kernel
extends to $J$ since the trace quotient is free. Likewise primitivity
of $\delta$ in the trace dual means $\Tr(\delta O)=\Z$.
The trace-zero lattice $\Lambda_\delta$ in $\delta O$ has covolume
$t\sqrt e/Y$ and contains $t\Lambda$, so its dual minimum is at least
$cD^\eta/t$ by \eqref{eq:sep}.

We treat the fixed window by taking $\rho=1$ and allowing a fixed
translation and shape. Take a reduced basis of $\Lambda_\delta$ as
in Section~\ref{sec:modules}, with orthogonalized lengths $h_j$.
Then $h_j\ll D^{-\eta}$ and the basis vectors have lengths $O_e(h_j)$.
Choose a trace-one origin within $O(D^{-\eta})$ of the window center
by rounding. Integer coordinates of the points lie in a box
\begin{equation}\label{eq:sides}
 |z_j|\le L_j,\qquad L_j\asymp \rho/h_j,\qquad
 \prod_j L_j\asymp V_\rho:=Y\rho^n/t,\qquad
 L_{\min}\gg\rho D^\eta.
\end{equation}
Indeed size reduction gives
$|z_i|\le C\rho/h_i+\frac12\sum_{j>i}|z_j|$ successively from the
last coordinate, with $h_i\ll_e h_j$ for $i\le j$. Round $L_j$ up.

For any fixed positive integer $m_0$ each class of trace one modulo
$m_0\delta O$ lifts to trace exactly one, since the trace is onto.
It is then a coset of $m_0\Lambda_\delta$. The cell diameter
$O(m_0 D^{-\eta})$ is $o(\rho)$, so the count in each class is the
window volume divided by $m_0^n t\sqrt e/Y$, up to $o(V_\rho)$.
This follows by bounding the volume within one cell diameter of
the finitely many boundary faces. Only fixed moduli are used in
this asymptotic.

\subsection{Local proportions}
The subgroup $\ip^2/p^2O$ of $O/p^2O$ has index $P^2$, $P=N\ip$.
Its image under the trace functional either omits 1 or is the whole
cyclic group. In the latter case equal fiber sizes give forbidden
fraction $P^{-2}$ among trace-one residues. Thus
$\kappa_p\ge1-e/p^2$.

For positivity at all primes decompose $O/p^2O$ into its local
summands. At least one trace map is onto $\Z/p^2\Z$, since proper
subgroups are contained in $p\Z/p^2\Z$. On each non-onto summand
choose the local element 1. It avoids $\ip^2$ and its contribution
is divisible by $p$. The remaining prescribed sum is a unit.
Distribute it as a sum of nonzero residues on the onto summands.
For one summand this is immediate. For two or more choose all but
the last two arbitrarily nonzero and avoid at most two residues
for the penultimate choice, using $p^2\ge4$. No nonzero trace fiber
in an onto summand lies entirely in the forbidden subgroup. Otherwise
the trace kernel of index $p^2$ lies in that subgroup of index
$P^2\ge p^2$, forcing equality and making it the zero fiber.
Hence $\kappa_p\ge p^{-2n}$. Combined with the preceding bound this
proves the uniform positive product. For fixed $B$ the Chinese
remainder theorem and the cell count prove the asserted volume
formula with exclusions and product restricted to $p\le B$.

\subsection{Large primes and proper affine spans}
Let $H_\ip$ count points in the window with $a\in\ip^2$, before
any other exclusions. When occupied, the difference lattice
$\Lambda_\delta\cap\delta\ip^2$ has index $P^2$ in $\Lambda_\delta$.
Indeed a trace-one point in $\delta\ip^2$ splits off the same trace
summand in both modules. If the points affinely span the trace plane,
$n$ independent differences have length $O(\rho)$. Their sublattice
has covering radius $O(\rho)$ and so does the full difference lattice.
Disjoint Voronoi cell interiors about the points lie in a region of
volume $O(\rho^n)$. Consequently $H_\ip\ll V_\rho/P^2$, for total cost
$O(V_\rho/B)$ over these primes above $p>B$.

The other occupied sets lie on proper affine hyperplanes in the
coordinates of \eqref{eq:sides}. Omitting a coordinate with nonzero
coefficient shows $H_\ip\ll V_\rho/L_{\min}$. For fixed
$0<\epsilon<\eta$, all such primes with $P\le D^\epsilon$ cost
$O(D^\epsilon V_\rho/L_{\min})=o(V_\rho)$. At the other end,
$P^2\le Na=(D/t)\prod_i\gamma_i\le D$. There are
$O_e(Y/\log Y)$ prime ideals of norm at most $Y$, by the elementary
prime-counting upper bound. Those with $H_\ip\le K_0$ therefore
cost $O_e(K_0Y/\log Y)$. This includes all proper spans for $n=1$
if $K_0\ge1$.

For $n\ge2$ group the remaining primes by $k\le H_\ip<2k$ with
$k$ dyadic, $k>K_0/2$. The following subdivision is common to
\emph{all} the hyperplanes in a group. Relabel $L_1=L_{\min}$,
and choose $u\ge1$ with
\[
 \prod_{i=2}^n\min(u,L_i)=c_n k
\]
for a sufficiently small fixed $c_n>0$ and sufficiently large $K_0$.
This is possible since $k\le3^{n-1}\prod_{i=2}^n L_i$ by projection.
Divide $[-L_i,L_i]$ into $s_i=\lfloor\min(u,L_i)\rfloor$ equal
intervals. In coordinates rescaled to make each small interval of
length one, solve the hyperplane equation for a coordinate of
largest absolute normal coefficient. For each choice of the other
intervals the solved coordinate varies over length at most $n-1$.
Thus even counting boundary contacts, at most
$(n+2)\prod_{i=2}^n s_i<k$ small boxes meet the hyperplane,
since $s_1$ is minimal.

Two points lie in one box. Their nonzero difference $\lambda$ has
integer coordinates bounded by $2L_i/s_i$. The total number of
possible differences, independently of the prime, is
\begin{equation}\label{eq:diffs}
 \ll_e\frac{\prod_i L_i}{\prod_i s_i}
 \ll \frac{V_\rho}{k\min(L_{\min},k^{1/(n-1)})}.
\end{equation}
Here $u\ge(c_n k)^{1/(n-1)}$ and flooring costs at most two per
factor. For each actual difference $\lambda/\delta$ is a nonzero
integer of $K$ lying in $\ip^2$, of norm $O(D)$ since the embeddings
of $\lambda$ are bounded. It has $O_{e,\epsilon}(1)$ prime divisors
of norm $>D^\epsilon$. Charge one such difference to each prime.
Multiplying \eqref{eq:diffs} by $2k$ and summing the dyadic groups
gives a total
\begin{equation}\label{eq:sievecost}
 \ll V_\rho\left(\frac{\log D}{L_{\min}}
                   +K_0^{-1/(n-1)}\right).
\end{equation}
The second sum is geometric. No count of the hyperplanes themselves
enters the bound.

For a fixed window let $D$ tend to infinity with $B,K_0$ fixed,
then let both cutoffs grow. The product tail is uniform by the local
bounds, and this proves \eqref{eq:asymp}. In the shrinking window
the truncated main term is at least a fixed positive multiple of
$V_\rho$. Choose $B$ and $K_0$ sufficiently large to make the
full-span tail and the second term of \eqref{eq:sievecost} small
fractions of it. The implied constants here are independent of
$C_*$, by scaling the fixed shape in \eqref{eq:sides}. Next choose
$C_*$ large enough to absorb $O_e(K_0Y/\log Y)$, since
$V_\rho=C_*^n Y/(t\log D)$ and $t\le t_0$. All remaining relative
errors tend to zero with these constants fixed. This proves
Proposition~\ref{prop:sieve}.

\subsection{The fields and the mandatory classes}
\begin{proof}[Proof of Theorem~\ref{thm:C}]
In the shrinking window the deviations $\gamma_i-1/e$ sum to zero,
so the linear term in the product expansion about the barycenter
vanishes. Hence $Na=(D/t)\prod_i\gamma_i$ satisfies
\eqref{eq:lower}. All coordinate ratios between any two points
are in $(1/2,2)$ for sufficiently large $D$. If their quotient
is a square unit $u^2$, all conjugates of $u^2-1$ have modulus less
than one, forcing $u^2=1$. Proposition~\ref{prop:sieve} therefore
counts distinct classes. For any fixed $t$ and coefficient
$c'<1/(t e^e)$ the fixed-window assertion gives even $\gg\sqrt D$
classes with $Na>c'D$, by taking a sufficiently small fixed
neighborhood of the barycenter.

The functional $b\mapsto\Tr(\delta b)$ takes positive integer values
on $O^+$ and equals 1 at $a$, proving additive indecomposability.
This use of the trace is discussed in \cite[\S5.2]{ChenR}.
The sieve ensures that $(a)$ is squarefree, a sufficient hypothesis
for \cite[Theorem~4.2]{KKR}. Here is the omission argument, including
the strictly nonclassical case. For any finite test list missing the
class of $a$, form a diagonal lattice with one coefficient per listed
class. It represents all the tests. A representation of $a$ would
have just one nonzero summand $b x^2$, by indecomposability. Since
$(a)$ is squarefree, $x$ is a unit, a contradiction. For the empty
list one may use a single sufficiently large coefficient.
To obtain a strictly nonclassical witness append
$M(x^2+xy+y^2)$ with $M$ an odd rational integer larger than every
conjugate of $a$. Its mixed coefficient is outside $2O$, and any
nonzero value of the unscaled binary form has some conjugate at
least one by its norm. Thus this block cannot help represent $a$.
Taking all classes below the right side of \eqref{eq:lower} as
the list and $M$ larger than all conjugates of the finitely many
selected values gives witnesses missing the whole collection at once.

For primitive $K$, each $x\in O\setminus\Z$ generates $K$. Comparing
the power-basis discriminant with $D$ gives
$D\le(2\norm{\Pi x}_2)^{e(e-1)}$, proving \eqref{eq:sep}.
In particular the result applies when such a field has a totally
positive generator of $J$.

For the degree-$e$ subfield of $\Q(\zeta_q)$ in the theorem,
Yatsyna \cite[Lemma~4.1]{Yat} gives $D=q^{e-1}$ and the totally
positive generator
\[
 \delta=N_{\Q(\zeta_q)/K}(1-\zeta_q)/q
\]
of $J$, where the numerator denotes the relative field norm.
For separation use the period basis and Gauss sum calculation
of \cite[\S5.4]{ChenW}, specialized to prime conductor, or
\cite[\S4]{Yat}. The trace Gram in the integral period basis is
$q\,\mathrm{Id}-((q-1)/e)\one\one^{\mathsf T}$, and the periods
sum to $-1$. Thus projection off constants multiplies the length
of a projected coefficient vector by $\sqrt q$. Two unequal integer
coordinates differ by at least one, giving projected length at least
$1/\sqrt2$ before this multiplication. This verifies \eqref{eq:sep}
also for composite degree, and $t=1$.
\end{proof}

\subsection{Limits of the lower bound}
For any totally positive $\delta'\in J$ with $\Tr(\delta'a)=1$ we
have $D\,N\delta'\ge1$. The arithmetic-geometric mean gives
$Na\le D/e^e$. Thus the coefficient for prime conductor is optimal
for this trace certificate. Squarefreeness matters even at the
ceiling. In $\Q(\sqrt{17})$, let $w=(1+\sqrt{17})/2$ and
$\delta=(2w-5)/\sqrt{17}\in J^+$. Then
\[
 a=(2+w)^2=8+5w,\qquad \delta a=w/\sqrt{17},\quad
 \Tr(\delta a)=1,\quad Na=4=\lfloor17/4\rfloor .
\]
Representing 1 already forces this $a$.

There is no pointwise linear lower bound valid for every field.
For squarefree $n^2-1$ and large $n$, \cite[Theorem~1.4]{KMVY}
gives minimal sets of 18 and 58 elements in the classical and
integer-valued cases, respectively, over $\Q(\sqrt{n^2-1})$.
They consist of fixed rational tests and their multiples by
$n+\sqrt{n^2-1}$, a unit of norm one. In particular $T(K)\le290^2$
on this infinite family.

\section{Open questions}
Does finiteness through rank seven persist when the degree is
unrestricted? The finite tree here depends on the degree. For fixed
$e$, let $T_e(Y)$ be the maximum of $T(K)$ over fields of discriminant
at most $Y$. Primes $q\equiv1\pmod{2e}$ can be chosen just below
$Y^{1/(e-1)}$ with ratio tending to one, by the prime number theorem
in arithmetic progressions. Theorems~\ref{thm:B} and \ref{thm:C}
therefore give
\[
 (1/e^e-o(1))Y\le T_e(Y)\ll_{e,\eps}Y^{21/5+\eps}.
\]
The sharp worst-case exponent between 1 and $21/5$ remains open.
The last upper bound absorbs finitely many exceptional fields using
existence of finite criteria. Computing thresholds for all the
exceptional small-discriminant fields is a separate open problem.

\appendix
\section{Nine tests for rank nine}\label{sec:appendix}
Let $F=\Q(\sqrt5)$, $w=(1+\sqrt5)/2$, with $w_1>0>w_2$.
Suppose $K/F$ is any totally real quadratic extension, with absolute
discriminant $D_K\ge10^{82}$. We give nine tests for independence,
without assuming normality over $\Q$.

The Minkowski class bound $\sqrt5/2<2$ gives class number one.
Use $\OK=\OF\oplus\OF\theta$ and $\pi$ as in
Section~\ref{sec:relative}. Multiplying $\theta$ by a power of $w$
multiplies the gap ratio by a power of $w_1^2$, so choose
$1/w_1\le g_1/g_2\le w_1$. By \eqref{eq:gaps},
\[
 g_1g_2=\sqrt{D_K}/5,\qquad H=\min(g_1,g_2)\ge10^{20},
 \qquad g_j\le2H .
\]
For $a=1,w$ choose $\beta_a=a\theta+b_a$, rounding the two negative
minima shifted by 2 in the basis $1,w$ of $\OF$. The rounding error
is at most $(1+w_1)/2<2$ at either place. Thus each pair has a small
value $0<r<4$ and a large value $r+|a_j|g_j\le5H$. At place 1
both lists have their large value at the first lift. At place 2
their large values occur at opposite lifts.

\begin{proposition}\label{prop:nine}
With $S=\{1,2,311\}$, representing
\[
 S\ \cup\ \beta_1 S\ \cup\ \beta_w S
\]
forces rank at least nine. Each norm is at most
$80\cdot311^4\sqrt{D_K}$.
\end{proposition}
\begin{proof}
Write $K_0=311$. The norm estimate follows from
$4^2(5H)^2K_0^4\le80K_0^4\sqrt{D_K}$. Use one representative
per target. For each full pairing $z$, the two images of
$\pi(z)\in\OF$ are the differences of lifted pairings divided by
$g_j$. For two old vectors their absolute values are at most
$4K_0/H$, and for old and new at most
$2K_0(\sqrt{5H}+2)/H\le9K_0/\sqrt H$.
Between the two new lists the bounds at places 1 and 2 are,
respectively,
\[
 2K_0(5H+4)/H\le12K_0,\qquad
 4K_0\sqrt{20H}/H\le18K_0/\sqrt H .
\]
Each product is less than one since $216K_0^2<\sqrt H$.
Thus all three mixed blocks and the old Gram have entries in $F$.

Use the old full Gram and for each new list the matrix
$C_a=\pi(B)/a$, applying $\pi$ entrywise. These are integral
$F$-matrices since $a$ is a unit. Each has diagonal $2k$, $k\in S$.
At either place $C_a$ is the difference of the large- and small-lift
Grams divided by $|a_j|g_j$. Cauchy--Schwarz and $|a_j|>1/2$
give for all three matrices
\[
 |C_{kl}|\le2\sqrt{kl}(1+16/H).
\]
For their $(1,2)$-entry $b$, $8-b^2\ne0$ since $\sqrt2\notin F$.
A negative conjugate would have modulus at most $512/H$ by this
bound, and the other has modulus at most 8. This contradicts
integrality of the norm. Hence $8-b^2$ is totally positive.

Write $b=i+jw$. Then $|j|\sqrt5<2\sqrt8$ and $|2i+j|<2\sqrt8$.
Imposing both conjugate inequalities gives exactly the following
possibilities up to sign. The second row gives a root of
$X^2-X-1$ modulo 311 for each column.
\[
\begin{array}{c|rrrrrrrr}
 b&0&1&2&w&1-w&1+w&2-w&2w-1\\ \hline
 w\bmod\ip&59&59&59&253&59&59&59&59
\end{array}
\]
For example the enumeration tests
$h=32-(2i+j)^2-5j^2>0$ and $h^2>20(2i+j)^2j^2$.
In each column $(b^2-8)^{155}\equiv-1\pmod\ip$, by reduction
using the second row. Thus $x^2+bxy+2y^2$ is anisotropic modulo
the indicated degree-one prime above 311. Every nonzero value over
$F$ has even valuation there. If the three-by-three matrix were
singular, the Schur complement of its nonsingular leading binary
minor would give a representation of 311 by this binary form.
The prime is unramified, a contradiction.

For each matrix divide entry $kl$ by $2\sqrt{kl}$, obtaining a
real matrix $G$ at each place of trace 3. The normalized small-lift
error is positive semidefinite with diagonal at most $8/H$, so
$\lambda_{\min}(G)\ge-24/H$. Thus $|\det G|\le2$ at either place.
Indeed for nonnegative eigenvalues use the arithmetic-geometric
mean, and otherwise use $(24/H)(3+48/H)^2<2$.
The normalization divides the determinant by $d=16K_0$.
The nonzero integral determinant before normalization therefore
gives $|\det G|\ge1/(2d^2)$ at place 1. Each cofactor has modulus
at most $2(1+16/H)^2<3$, so the maximum row-sum norm of $G^{-1}$
is at most $18d^2$.

At the first lift of place 1 divide each representative by
$\sqrt{2k}$ and each new one additionally by $\sqrt{|a_1|g_1}$.
The real full Gram differs from the block diagonal of the three
$G$'s by at most $4/H$ per entry within the blocks, since
$|a_1|\ge1$. For the mixed entries use equality of lifted pairings
and measure at the shared small lift. This gives at most $2/\sqrt H$
between old and new, and $4/H$ between the two new lists.
The perturbation has maximum row-sum norm at most $18/\sqrt H$.
Since $18^2(16\cdot311)^2<10^{10}\le\sqrt H$, the product with
the block inverse has norm less than one. The full matrix is
nonsingular, proving independence.
\end{proof}

\subsection*{Finite checks}
The companion \texttt{verify\_certificates.py} checks the rational
inequalities in \eqref{eq:table}, the residue and perturbation
calculations of Proposition~\ref{prop:nine}, and finite examples for
the Gram, Fourier and sieve arguments. These computations test particular identities and
inequalities. The limiting and uniform estimates are proved in the
text.

\subsection*{Use of generative AI}
The author used generative AI to explore the mathematics, develop
and check proofs, draft the manuscript and prepare the verification
code. The author takes responsibility for the paper.

\end{document}